\documentclass[11pt,a4paper]{article}
\usepackage[hmargin=.92in,top=.96in,bottom=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,microtype,xcolor}
\definecolor{inkblue}{RGB}{18,67,105}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={A one-bubble inequality and non-Gaussian limits of the critical three-dimensional Ising model},
  pdfsubject={Random currents and the fourth cumulant of Ising spins},pdfauthor={},
  pdfkeywords={Ising model, random currents, fourth cumulant, scaling limits}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doilink}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\one}{\mathbf1}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\cH}{\mathcal H}
\newcommand{\dd}{\mathrm d}
\newcommand{\kb}{\kappa_{\mathrm b}}
\title{\vspace{-1.1cm}A one-bubble inequality and non-Gaussian limits\\
of the critical three-dimensional Ising model}
\author{}
\date{12 December 2026}
\begin{document}
\maketitle

\begin{abstract}
For the critical nearest-neighbour Ising ferromagnet on
$\mathbb{Z}^3$ at zero field, let $X_R$ be the sum of the two-point
function over the cube of radius $R$ about the origin. We find an
unbounded set of dyadic radii determined by the two-point function.
For each $K>0$ there is a constant $c_K>0$ such that, at all
sufficiently large radii $R$ in this set, the negative fourth
cumulant of four spins at sites of diameter at most $KR$ is at least
$c_K(X_R/R^3)^2$. Every subsequential limit of the normalized spin
field along these radii has strictly negative fourth cumulant for
every quartet of nonzero, nonnegative smooth tests with disjoint
compact supports. In particular, these limits are non-Gaussian.

We compare linear prediction across a cube boundary with and
without observation noise. A negligible fourth cumulant would
force a local inverse for the limiting covariance, contradicting
the choice of radii. The four-current inequality used in the proof
also gives the lower bound $(3-\sqrt{3})\chi^4/(4B)$ for the
integrated negative fourth cumulant of a translation-invariant
zero-field Ising ferromagnet in any dimension at finite
susceptibility $\chi$, where $B$ is the bubble diagram.
\end{abstract}

\begin{center}
\href{https://github.com/tzu-chen/ising-fourth-cumulant/tree/v0.1.0}{Finite certificates and partial Lean proofs}
\end{center}

\begingroup
\small
\let\sectionspace\addvspace
\renewcommand{\addvspace}[1]{\sectionspace{.38em}}
\tableofcontents
\endgroup
\clearpage

\section{Results and proof strategy}\label{sec:main}

The joint fourth cumulant of centred Gaussian variables vanishes.
For four spins in a zero-field Ising ferromagnet it is nonpositive.
Does it stay strictly negative under rescaling, even for blocks
with disjoint supports? We answer this question along a common
sequence of scales for the critical cubic model.

\subsection{Conventions and the integrated bound}

On a finite loopless graph $D=(V_D,E_D)$ let $\sigma_x\in\{-1,1\}$.
Each edge coupling $K_e\ge0$ includes the inverse temperature.
At zero field put
\[
 Z_D=2^{-|V_D|}\sum_\sigma
       \exp\Big(\sum_{e=xy}K_e\sigma_x\sigma_y\Big),\qquad
 \langle A\rangle_D=\frac{2^{-|V_D|}}{Z_D}\sum_\sigma
       A(\sigma)\exp\Big(\sum_{e=xy}K_e\sigma_x\sigma_y\Big).
\]
For a vector $f$ write $\sigma(f)=\sum_x f(x)\sigma_x$.
An argument in a correlation function can be a site, a coefficient
vector or the corresponding spin sum. We set $G(x,y)=\langle
\sigma_x\sigma_y\rangle$ and $G(f,h)=f^{\mathsf T}Gh$ in counting
measure. For four centred spin sums $A_j$ let $U_4$ be their joint
fourth cumulant and $J=-U_4/2$. Thus
\begin{equation}\label{eq:definition}
  2J(A_1,A_2,A_3,A_4)
     =\sum_{ij\mid kl}G(A_i,A_j)G(A_k,A_l)
                  -\langle A_1A_2A_3A_4\rangle ,
\end{equation}
where the pairings are $12\mid34,13\mid24,14\mid23$.
For site arguments $J\ge0$ by the switching argument in
Section~\ref{sec:switch}. In particular $J(a,z,z,b)=G(a,z)G(z,b)$.

On $\Z^d$ we use the free limit obtained by exhausting the lattice
with finite induced graphs. For translation-invariant pair
interactions $K_{xy}=K_{y-x}$ the limit is translation invariant.
We give the monotonicity argument below. Define
\[
 \chi=\sum_x G(0,x),\qquad B=\sum_x G(0,x)^2,\qquad
 D_4=-\sum_{a,b,c}U_4(0,a,b,c).
\]
The sums are over the full lattice. We allow $D_4=+\infty$.

\begin{theorem}[Integrated one-bubble inequality]\label{cor:integratedonebubble}
For a translation-invariant zero-field ferromagnetic Ising model
with pair interactions on $\Z^d$ in the free state, if $\chi<\infty$,
then
\begin{equation}
 D_4\ \ge\ \frac{3-\sqrt3}{4}\,\frac{\chi^4}{B}.
 \label{eq:integratedonebubble}
\end{equation}
The same inequality holds on a finite translation-invariant torus
with all sums over its vertices.
\end{theorem}

This is the Ising case of the proposed bound of Fern\'andez,
Fr\"ohlich and Sokal \cite[Section~14.1.6, (14.76)]{ffs}.
The single power of $B$ comes from two visits, one in each of two
independent pairs of currents. For a related torus bound involving
the temperature derivative of $\chi$, see Liu, Panis and Slade
\cite[Proposition~1.11, (1.34)]{lps}. Their Theorem~1.4 concerns
a volume-dependent temperature below criticality in $d>4$.

\subsection{A common sequence at criticality}

At criticality we consider the zero-field nearest-neighbour model
on $\Z^3$ with $K_e=\beta_c$. The spontaneous magnetization vanishes
and the free state is the unique critical lattice Gibbs state
\cite[Corollary~1.5 and Proposition~B.1]{ads}. Write
$G_c(x,y)=G_c(y-x)$ and use the subscript $c$ also for $U_4,J$.
Use the maximum norm for distances, diameters and cubes
$\Lambda_s=\{x\in\Z^3:|x|\le s\}$. Integer parts in a lattice
radius are understood. A dyadic scale is $2^j$ with $j$ an integer.
For $R\ge1$ and a continuum test $f$, put
\[
 X_s=\sum_{x\in\Lambda_s}G_c(x),\qquad X=X_R,\quad
 N=R^3,\quad g=X/N,\qquad f_R(x)=f(x/R).
\]
In particular $N$ is a volume scale. We keep $|\Lambda_R|$ for
the actual number of lattice sites.

\begin{theorem}[Critical fourth cumulant]\label{thm:fourth}
There is an unbounded set $\mathcal R$ of dyadic radii, determined
by the two-point function alone, with the following property. For
every fixed $K>0$ there is $c_K>0$ such that, at all sufficiently
large $R\in\mathcal R$,
\begin{equation}
 \min_{\operatorname{diam}\{x_1,x_2,x_3,x_4\}\le KR}
           J_c(x_1,x_2,x_3,x_4)\ge c_K (X_R/R^3)^2.         \label{eq:point}
\end{equation}
For any four fixed, nonzero, nonnegative smooth functions $f_j$
of pairwise disjoint compact supports in $\R^3$, put $F_j=(f_j)_R$.
Then
\begin{equation}
 \liminf_{\substack{R\to\infty\\R\in\mathcal R}}D_R>0,\qquad
 D_R=\frac{2J_c(F_1,F_2,F_3,F_4)}{(NX)^2}.                \label{eq:target}
\end{equation}
In particular $\limsup_j D_{2^j}>0$.
\end{theorem}

\begin{corollary}[Non-Gaussian spin fields]\label{cor:field}
The laws of
\[
       \mathcal S_R(f)=\frac{\sum_x f(x/R)\sigma_x}{\sqrt{NX}}
\]
are tight in the space of tempered distributions with its strong
topology. Every subsequential limit
along $\mathcal R$ is reflection positive across the coordinate
planes and has strictly negative joint fourth cumulant for every
quartet in Theorem~\ref{thm:fourth}. In particular it is
non-Gaussian.
\end{corollary}

The pointwise estimate allows coincident sites and sites moving
with $R$. For each fixed nonzero nonnegative compact smooth test,
$G_c(f_R,f_R)$ is comparable to $NX$ on these radii. The strict
sign thus persists under normalization to unit variance. In four
dimensions the critical Ising scaling limits are Gaussian
\cite[Theorem~1.2 and the discussion after (1.20)]{adc}.
In three dimensions our conclusion concerns
a common sequence. We make no claim about other sequences, uniqueness
of the field limit or conformal invariance.

\subsection{Proof strategy}

We first fix the multigraph of all edge copies in four currents.
Comparing two independent colourings of those copies gives a
quadratic inequality on the counts of the three pairings
(Proposition~\ref{prop:counts}). With a common observation site it
gives Theorem~\ref{cor:integratedonebubble}. Keeping two observation
sites separate lets us change two arguments of $J$ at a time
(Proposition~\ref{prop:transport}).

Section~\ref{sec:choice} selects two types of radii. On the first,
a geometric sum bounds the bubble in a box by $CX_R^2/R^3$,
and the common-site comparison suffices. On the second, we have
lower bounds for $X_{sR}/X_R$. If \eqref{eq:point} failed there,
two applications of the two-site comparison would make the fourth
cumulant negligible on every fixed rescaled box.

Cut the bonds across a cube boundary and predict a spin sum from
spins in a thin shell around the cut. For exact observations,
restoring the bonds decreases the residual variance by a signed-field
inequality of Ding, Song and Sun \cite{dss}. With noisy observations
and a negligible fourth cumulant, we obtain the reverse inequality
in the limit for nonnegative tests. The key cancellation
\eqref{eq:diag} uses a repeated spin to control the cost of requiring
two current components to be disjoint.

We take the free limit, then the scaling limit, then send the noise
to zero. The prediction errors on opposite sides of the shell are
now orthogonal. This forces the inverse covariance to be local.
Sections~\ref{sec:inverse}--\ref{sec:field} show that the limiting
covariance then has mass at most $Cs^2$ in a cube of small radius
$s$, contradicting the lower bound $s^{7/4}$ on the chosen scales,
and deduce the field statement.

\paragraph{External estimates.}
The critical argument uses the following estimates.
Statement numbers refer to the versions in the bibliography.
\begin{center}
\small
\begin{tabular}{@{}p{.36\linewidth}p{.605\linewidth}@{}}
\toprule
Source & Hypotheses and use\\
\midrule
\raggedright \cite{ads}, Corollary~1.5 and Proposition~B.1 &
At the critical point of the nearest-neighbour cubic ferromagnet,
vanishing spontaneous magnetization gives lattice uniqueness.\\[3pt]
\raggedright \cite{adc}, (1.19), Propositions~5.1, 5.3, 5.4, Theorem~5.6 and Corollary~5.8 &
For the same model we use the critical spatial and susceptibility
bounds. We apply finite correlation length, transfer and the Fourier
comparisons below criticality before taking the limit.\\[3pt]
\raggedright \cite{dss}, Corollary~1.3 &
On finite ferromagnets the zero-field pair bounds the covariance
in any real field, including the fields induced by conditioning.\\
\bottomrule
\end{tabular}
\end{center}

\section{Spin products and current components}\label{sec:switch}

We give the counting arguments on an arbitrary finite graph.
This will allow us to use the same identities after deleting
vertices or adding leaves. The two-current construction is the
switching method of \cite[Section~3.2 and Appendix~A.2]{adc}.

\subsection{Counting with prescribed boundaries}

A current $n$ assigns an integer $n_e\ge0$ to each edge, with
weight $w(n)=\prod_e K_e^{n_e}/n_e!$. Its boundary $\partial n$
consists of the vertices of odd total degree. If $A$ is a list of
vertices, also write $A$ for the set of vertices of odd multiplicity
in the list when specifying a boundary. Juxtaposition in a source
set means addition modulo two. In particular $aa=0$, where $0$
is the empty set. Put $\sigma_A=\prod_{x\in A}\sigma_x$.
Expanding each exponential in the spin sum and averaging the
independent reference signs gives
\begin{equation}\label{eq:current}
 Z_D\langle\sigma_A\rangle_D=\sum_{\partial n=A}w(n).
\end{equation}
Indeed a term survives exactly when the total power of every spin
is even. For several independent currents the superscripts in
$\PP^{A,B}$ and $\E^{A,B}$ specify their respective sources.
Whenever a source set has zero mass, a formula involving its
probability is understood after multiplication by that mass.

For $k$ currents, first fix their total $M$, distinguish the $M_e$
copies of each edge and count assignments of the copies to $k$
colours. Each assignment contributes the same factor
\begin{equation}\label{eq:mult}
 c_M^{(k)}=Z_D^{-k}\prod_e \frac{K_e^{M_e}}{M_e!}
\end{equation}
to a product of $k$ spin moments. For prescribed multiplicities
$n_e^{(j)}$ the multinomial factor
$\prod_e (M_e!/\prod_j n_e^{(j)}!)$ recovers the product of the
current weights divided by $Z_D^k$. The same count works with
an event indicator depending on the currents, since it is constant
on assignments with the same colour multiplicities.

For two colours with $\partial M=A+B$, a choice of first-colour
boundary $A$ is feasible precisely when every connected component
of $M$ contains an even number of elements of $A$. Necessity is
the degree sum formula. For sufficiency, join the elements of $A$
in pairs within each component and take the symmetric difference
of the paths. Addition of any fixed such edge set bijects splits
with first boundary zero to splits with first boundary $A$.
This proves equality of the counts for all feasible boundaries.
Equivalently one may switch colours along a path chosen from
the total, thereby changing both boundaries at the two ends.

The count for the split $A+B,0$ always dominates that for $A,B$.
Consequently
$\langle\sigma_{A+B}\rangle\ge\langle\sigma_A\rangle
\langle\sigma_B\rangle$. With $B=xy$ the difference is
$\partial_{K_{xy}}\langle\sigma_A\rangle$, so spin moments
increase with the couplings. They are nonnegative by
\eqref{eq:current}. We use these
zero-field Griffiths inequalities also to compare free subgraphs,
by adding isolated spins and then increasing couplings. Every
fixed product thus has a free limit. Its value is the supremum
over finite sets containing its support. This proves translation
invariance in the translation-invariant case. Convergence of all
spin products implies convergence of finite marginal probabilities
by expansion of the indicators of spin configurations.

\subsection{One visit, four marks and two visits}

Connectivity refers to the occupied union of the two currents.
In the $ij,0$ law mark the component $C_{ij}$ of $i$ and $j$.
If $i=j$ this is the component of that site, possibly a singleton.
The same convention applies to marked pairs in other laws.
Switching gives
\begin{align}
 G(i,j)\PP^{ij,0}(l\in C_{ij})&=G(i,l)G(l,j),\label{eq:visit}\\
 J(i,j,k,l)&=G(i,j)G(k,l)
       \PP^{ij,kl}(i,j,k,l\text{ in one component}).\label{eq:meet}
\end{align}
For \eqref{eq:visit} the split $il,lj$ is feasible exactly when
$l$ lies in the marked component of the $ij,0$ split. For
\eqref{eq:meet}, the four-source and vacuum split is always
feasible. All three pairings are feasible if the four marks are
together, and exactly one is feasible otherwise. Subtract the
four-source count from the sum over pairings, divide by two and
sum \eqref{eq:mult}. Count the marks with multiplicity in this
argument. In particular repeated arguments are allowed.

Upon deleting vertices we extend by zero a spin moment with
\emph{any} of its arguments on a deleted site, even when a removed
argument occurs twice. The cancellation of repeated sources
applies on the surviving graph only.

\paragraph{The correction for two visits.}
In the $ab,0$ law let $C_*=C_{ab}$, let $G'$ be the pair on
the complement of $C_*$ and put $d=G(i,l)-G'(i,l)$. We have
\begin{align}
 G(a,b)\E^{ab,0} d &= J(a,b,i,l),                            \label{eq:firstloss}\\
 G(a,b)\PP^{ab,0}(i,l\in C_*)
    &=G(i,l)\{G(a,i)G(b,l)+G(a,l)G(b,i)\}\nonumber\\
    &\hspace{8mm}{}-G(a,b)\E^{ab,0} d^2 .                   \label{eq:visits}
\end{align}
Expose $C_*$. Since crossing counts vanish, the exterior weights
factor from the interior, leaving two independent sourceless
currents. Replacing one exterior vacuum partition by its partition
with sources $il$ multiplies the weight by $G'(i,l)$. This counts
precisely the disconnections of the two marked components in
the $ab,il$ law. Subtraction from the full pair product gives
\eqref{eq:firstloss} by \eqref{eq:meet}. For the second formula
switch $il$ on the event $i\leftrightarrow l$. The new second
current has sources $il$ and forces this event. Before switching,
the connection is either in $C_*$ or in the exterior, where its
conditional probability is $G'(i,l)^2$ by the same switch in two
vacua. Hence
\[
 G(a,b)\big[\PP^{ab,0}(i,l\in C_*)+\E^{ab,0}G'(i,l)^2\big]
    =G(i,l)\langle\sigma_a\sigma_b\sigma_i\sigma_l\rangle .
\]
Use $G'(i,l)=G(i,l)-d$ and \eqref{eq:firstloss} to get
\eqref{eq:visits}, including $i=l$ and $a=b$.

In particular, discarding the nonnegative correction in
\eqref{eq:visits} gives the upper bound on two visits. We will
also need the correction itself in Section~\ref{sec:clock}.

\section{Four colours and two observation sites}\label{app:transport}

\subsection{The inequality at a fixed total}

Fix a labelled multigraph $M$ of edge copies whose odd vertices
are precisely the four distinct marks $x_1,\ldots,x_4$. Assign each
copy one of four colours. Let $L$ count assignments with all four
sources in colour one. For a pairing $\pi$, let $R_\pi$ count those
with the pair containing $x_1$ in colour one and the other pair in
colour two. Unspecified colours have no sources. Let $T$ count the
latter assignments in which the four marks are connected in the
union of the two source colours.

\begin{proposition}\label{prop:counts}
The meeting count $T$ is the same for all three pairings. We have
\begin{equation}\label{eq:twototalsquadratic}
 L^2\le\sum_\pi R_\pi^2,\qquad
 \sum_{\pi<\rho}(R_\pi-T)(R_\rho-T)\le T^2,\qquad
 R_\pi\ge T .
\end{equation}
In particular for any two distinct pairings,
\begin{equation}
       R_\pi R_{\pi'}\le T(R_\pi+R_{\pi'}).                 \label{eq:total}
\end{equation}
\end{proposition}
\begin{proof}
Fix the two vacuum colours first, with even boundary in each. In each remaining
component every feasible choice of first-colour boundary gives
the same number of allocations, by symmetric difference with
one such choice. Feasibility means even size in every component.
If the marks are together, all three pairings and the one-colour
boundary are feasible. If they are split, only their actual
pairing and the one-colour boundary are feasible. Thus $T$ is
common to the three pairings, $R_\pi\ge T$, and $L=\sum_\pi R_\pi-2T$.

It remains to prove $L^2\le\sum_\pi R_\pi^2$. We make two
independent copies of the colouring problem on the very same
labelled edges. The square is taken at this stage, so it will
be enough to determine the sign of a single expectation.

Label the colours by
$F=\mathbb F_2^2$, put $q(p)=p_1p_2$ and $J_0p=(p_2,p_1)$.
At every vertex take eight independent fair signs
$s_p,t_p$ ($p\in F$), independently from vertex to vertex. Set
\[
    \phi_{h,i}=\tfrac12(-1)^{q(i)}
                 \sum_{p\in F}(-1)^{i\cdot p}s_p t_{p+h}.
\]
All mixed monomial expectations of these sixteen variables at
one vertex are nonnegative. To check this, write the two sign
vectors as
\[
 s_p=(-1)^{a q(p)+u\cdot p+c},\qquad
 t_p=(-1)^{b q(p)+v\cdot p+d}.
\]
The four binary coefficients for each function on $F$ are unique,
so the parameters are independent uniform bits or pairs of bits.
Put $\lambda=u+v$. When $a=b$, the only nonzero entries have
$i=\lambda+bJ_0h$, and there
\[
        \phi_{h,i}=2(-1)^{(v+b\lambda)\cdot h+c+d+q(\lambda)} .
\]
Conditionally on $a,b,\lambda$, the sign is a uniform random
affine character in $h$, so products have mean zero or a positive
power of two, including one. When $a\ne b$, the four-term sum
$\frac12\sum_p(-1)^{q(p)+z\cdot p}=(-1)^{q(z)}$ gives
\[
   \phi_{h,i}=(-1)^{(J_0\lambda)\cdot i+(v+b\lambda)\cdot h+
                            c+d+q(\lambda)+b\,i\cdot h}.
\]
Conditional on the event $a\ne b$ alone, the variables
$J_0\lambda,v+b\lambda,c+d+q(\lambda),b$ are independent
and uniform. Indeed, $b$ is fair on this event. At fixed $b$
the first two are an invertible linear change of $u,v$, and the
third uses the independent fair bit $c+d$. A product has mean
one if all four coefficients in its combined sign exponent
vanish and zero otherwise.

At each edge $xy$ the scalar product of the two $\phi$ vectors
is $(\sum_p s_p(x)s_p(y))(\sum_p t_p(x)t_p(y))$, by orthogonality
of the signed Walsh matrix $O_{ip}=(-1)^{q(i)+i\cdot p}/2$ applied
at each $h$. Index the four marks by the four different $i\in F$.
Take the expectation of the product of these scalar products over
the labelled edges, with an insertion $\prod_i\phi_{0,i}(x_i)$.
Expansion in $\phi$ gives a nonnegative answer by the single-site
calculation. For the expansion in $s,t$, choose a colour $p_i$
at each inserted vertex. Both copies see the same inserted
colour there because $h=0$. Each edge chooses one colour for
the $s$ factors and another, independently, for the $t$ factors.
Averaging the signs requires even degree in each colour after
inserting the marks. The surviving count is therefore the square
of the single allocation count, with coefficient
$\prod_i O_{i p_i}$. An odd number of occurrences of any inserted
colour gives zero. The coefficient for the four equal insertions
after summing their common colour is $\sum_p\prod_i O_{ip}=-1/4$.
The coefficient for each specified partition into pairs in distinct
colours, summed over those colours, is $1/4$ by row orthogonality
and subtraction of the equal insertions. Explicitly, for a pairing
$ij\mid kl$ the sum over all $p,p'$ of $O_{ip}O_{jp}O_{kp'}O_{lp'}$
is zero, and its $p=p'$ part is $-1/4$. Thus the expectation is
$(\sum_\pi R_\pi^2-L^2)/4$. Substitution of $R_\pi=T+B_\pi$
and the expression for $L$ gives
$\sum_{\pi<\pi'}B_\pi B_{\pi'}\le T^2$. Since $B_\pi\ge0$, each product $B_\pi B_{\pi'}$ is at most $T^2$,
which is \eqref{eq:total}.
\end{proof}

\subsection{Transport of two arguments}

The following estimate lets us transfer smallness of a fourth
cumulant to other arguments. In this section $G,J$ refer to any
zero-field ferromagnet on a finite graph or in its free limit.

\begin{proposition}[Two observation sites]\label{prop:transport}
For four spin sums $A_i$ with nonnegative finitely supported
coefficients, set $a_i(u)=G(A_i,u)$ and
$H_{ij}(u,w)=a_i(u)a_j(w)+a_i(w)a_j(u)$. Then
\begin{align}
 &\left[\sum_{u,v}b(u,v)a_1(u)a_4(v)J(A_2,u,A_3,v)\right]^2
 \le J(A_1,A_2,A_3,A_4) \nonumber\\
 &\quad{}\times\sum_{ij\mid kl}\sum_{u,v,w,z}
 b(u,v)b(w,z)G(u,w)G(v,z)H_{ij}(u,w)H_{kl}(v,z),         \label{eq:transport}
\end{align}
for every finitely supported $b\ge0$. The sum runs only over
$12\mid34$ and $13\mid24$. The pair containing mark one takes
the first arguments $u,w$ of the two factors of $b$. Repeated
marks and nonsymmetric weights are allowed.
\end{proposition}
\begin{proof}
Start with distinct sites $x_j$ and fix the total $M$.
Write $R_0,R_1$ for the counts at $12\mid34,13\mid24$.
On the same labelled total let $C_{uv}$ count assignments with
respective colour sources
\[
                     x_1u,\ x_2u,\ x_3v,\ x_4v
\]
such that $u,v$ are connected in colours two and three together.
Switch those colours on a deterministic $uv$ path selected from
their total, using an empty path at $u=v$. This bijects the
restricted assignments to those with sources
$x_1u,x_2v,x_3u,x_4v$ and the same connection. Drop the connection
requirement in each count. Grouping colours by the common roots
$u,v$ gives groups $12\mid34$ before the switch and $13\mid24$
after it. At fixed group totals the two split counts multiply.
Within a group, splitting its two marks towards the common root
is possible exactly when the marked component visits that root.
The count then equals the count for a pair and a vacuum.

Let $\E_j$ denote expectation under the uniform law on the $R_j$
assignments. Group each source colour with a different vacuum colour.
Write $C_1,C_2$ for the two marked components, with $x_1\in C_1$,
and put $Z=\sum_{u\in C_1,v\in C_2} b(u,v)$. We have proved
$S_M:=\sum_{u,v}b(u,v)C_{uv}\le R_j\E_j Z$ for $j=0,1$.
Products $R_j\E_j$ are unnormalized sums, including for $R_j=0$.
Cauchy--Schwarz and \eqref{eq:total} give
\[
        S_M^2\le T\sum_{j=0,1}R_j\E_j Z^2 .
\]
Indeed add the bounds for $S_M^2/R_j$ and use
$1/R_0+1/R_1\ge1/T$ in the positive case. A zero count
forces $S_M=0$ if either $R_j$ or $T$ vanishes.

Multiply the square root by $c_M^{(4)}$ from \eqref{eq:mult}
and sum over totals, using Cauchy--Schwarz.
The sum of $T$ in these weights is $J(x_1,x_2,x_3,x_4)$ by the
four-mark switch. For the sum of $C_{uv}$, colours one and four are unrestricted
apart from their two sources. The connection in colours two and
three contributes exactly the meeting in \eqref{eq:meet}. Hence
the sum factors into
$G(x_1,u)G(x_4,v)J(x_2,u,x_3,v)$. To treat the second moments expand $Z^2$ with two pairs
$(u,v),(w,z)$ of observations. After summation over totals
the two groups of colours are independent, giving one two-visit
weight at $u,w$ and a second at $v,z$. Each such weight is bounded by
\[
 G(a,b)\PP^{ab,0}\{u,w\in C_{ab}\}
 \le G(u,w)\{G(a,u)G(b,w)+G(a,w)G(b,u)\}.
\]
This follows from \eqref{eq:visits} by dropping the squared loss.

These bounds give \eqref{eq:transport} for distinct sites.
For coincidences attach a separate source leaf to each of the
four original marks with positive finite coupling. The observations
stay on the original graph, whose spin law is unchanged after
summing out the leaves. Conditionally on the old spins the leaf
spins are independent with means $\tanh(K_e)$ times their parent
spins. Each of the four factors $\tanh(K_e)$ occurs twice on each
side and cancels. Sum the square-root inequality
against the four nonnegative endpoint weights and use Cauchy--Schwarz
again. Each term of the diagram contains each endpoint exactly once,
so the sums factor as claimed. The finite-support estimate passes
to free exhaustion since only spin moments remain.
\end{proof}

\section{The one-bubble inequality}\label{app:bubble}

\subsection{Using all three pairings at a common site}

When the two observation sites coincide, the connection used
in the previous section is automatic. We can use all three pairings
and keep the coefficient needed for the integrated bound. Fix
again a labelled total $M$ with four distinct odd vertices, now
denoted by $a_1,\ldots,a_4$. Retain $L,R_\pi,T$ of
Proposition~\ref{prop:counts}. We take the observation sites away
from the marks until we introduce leaves.

Let $S_z$ count allocations with sources $a_i,z$ in colour $i$ for
each of the four colours. Under the uniform law on the $R_\pi$ allocations, let
$I_z^\pi$ denote a visit to $z$ by both marked components, each
formed by grouping a source colour with one of the two vacuum
colours. The two groups become independent only after summing
over totals.
Let $J_\pi(z,w)$ count simultaneous visits to $z,w$ in that law.
For each pairing, switching at $z$ gives $S_z=R_\pi\Pr_\pi(I_z^\pi\mid M)$.
Indeed hold the two group totals fixed. A group with marks $a_i,a_j$
can be split into colours with boundaries $a_i+z,a_j+z$ precisely
when $z$ belongs to its marked component. The symmetric-difference
count above then equals its pair-source and vacuum split count.
The two group counts multiply.

\begin{lemma}\label{lem:three}
Put $\kb=(1+1/\sqrt3)/3$. At each fixed total,
\begin{equation}
 \Big(\sum_z b_z S_z\Big)^2
 \le \kb T\sum_\pi\sum_{z,w}b_zb_w J_\pi(z,w)
 \qquad(b_z\in\mathbb R).
 \label{eq:fixedtotalquadratic}
\end{equation}
\end{lemma}
\begin{proof}
If $T=0$, at least one $R_\pi$ vanishes and the single-visit identity
makes every $S_z$ zero. Otherwise Cauchy--Schwarz in pairing $\pi$
bounds $(\sum_z b_z S_z)^2/R_\pi$ by its own joint-visit quadratic form.
In fact, for $Z_\pi=\sum_z b_z\one_{I_z^\pi}$ one has
$\sum_z b_z S_z=R_\pi\E_\pi Z_\pi$ and
$R_\pi\E_\pi Z_\pi^2=\sum_{z,w} b_z b_w J_\pi(z,w)$.
After summing the three Cauchy--Schwarz estimates, it remains to show
\[
                  \sum_\pi T/R_\pi\ge 1/\kb.
\]

Number the pairings and set $\tan\alpha_j=(R_j-T)/T$,
$0\le\alpha_j<\pi/2$. By \eqref{eq:twototalsquadratic},
\[
 \cos(\alpha_1+\alpha_2+\alpha_3)=
 \Big(\prod_j\cos\alpha_j\Big)
     \Big(1-\sum_{i<j}\tan\alpha_i\tan\alpha_j\Big)\ge0.
\]
The sum of the angles is strictly less than $3\pi/2$, so it is at
most $\pi/2$.
Set $F(x)=1/(1+\tan x)$, with $F(\pi/2)=0$ by continuity.
For $x,y\ge0$, $x+y\le\pi/2$, we have $F(x)+F(y)\ge2F((x+y)/2)$.
Indeed $F(x)=(1+\tan(\pi/4-x))/2$, and the tangent addition formulas
give $\tan(t+s)+\tan(t-s)\ge2\tan t$ for the resulting
$t=\pi/4-(x+y)/2\ge0$, $s=(x-y)/2$. More explicitly the difference between the two sides
of this last tangent inequality is
$2\tan t(1+\tan^2 t)\tan^2s/(1-\tan^2t\,\tan^2s)\ge0$.
The function $F$ is decreasing. Averaging a largest and a smallest
angle repeatedly decreases their squared deviations from their mean
by half the squared difference. The angles therefore converge to
their common mean, which is at most $\pi/6$. Continuity gives
$\sum_{j=1}^3 T/R_j\ge3F(\pi/6)=1/\kb$. This proves
\eqref{eq:fixedtotalquadratic}.
\end{proof}

\subsection{Summing over the total current}

\begin{theorem}[A finite-graph one-bubble bound]
\label{thm:fourcurrentdiagram}
Let $G(x,y)=\langle\sigma_x\sigma_y\rangle$ on a finite zero-field
ferromagnetic Ising graph. Take nonnegative functions $f_1,\ldots,f_4$
on the vertices and nonnegative site weights $b_z$. Write
$g_i(z)=\sum_a f_i(a)G(a,z)$,
$H_{ij}(z,w)=g_i(z)g_j(w)+g_i(w)g_j(z)$ and
$U_4(f_1,f_2,f_3,f_4)$ for the multilinearly smeared fourth cumulant.
Then
\begin{align}
 \bigg(\sum_z b_z\prod_{i=1}^4g_i(z)\bigg)^2
 &\le \frac{-\kb U_4(f_1,f_2,f_3,f_4)}{2}\,
 \sum_{z,w}b_zb_wG(z,w)^2
       \sum_{ij\mid kl} H_{ij}(z,w)H_{kl}(z,w).
 \label{eq:fourcurrentdiagram}
\end{align}
Here all three pairings enter. The bound holds for finitely supported arguments and weights in a free
infinite-volume limit.
\end{theorem}
\begin{proof}
First use four fixed, distinct marks, with $z,w$ outside them. Write
$c_M=c_M^{(4)}$ as in \eqref{eq:mult}. In particular,
\[
 \sum_M c_M S_z=\prod_iG(a_i,z),\qquad
 \sum_M c_M T=-U_4(a_1,a_2,a_3,a_4)/2 .
\]
Multiply the square root of \eqref{eq:fixedtotalquadratic} by $c_M$
and sum in $M$, applying Cauchy--Schwarz. With
$Q_M=\sum_\pi\sum_{z,w}b_z b_w J_\pi(z,w)$ this reads
\[
 \left(\sum_z b_z\prod_iG(a_i,z)\right)^2
 \le \kb\left(\sum_M c_MT\right)\left(\sum_M c_M Q_M\right).
\]
After summation over $M$, each $J_\pi(z,w)$ contributes the
product of the two independent two-visit weights, one for each
pair of $\pi$. By \eqref{eq:visits}, the factor for $a_i,a_j$
is at most
\[
  G(z,w)[G(a_i,z)G(a_j,w)+G(a_i,w)G(a_j,z)] .
\]
The leaf argument of Proposition~\ref{prop:transport} applies
unchanged when marks coincide with each other or with observations.
Multiply the square-root bound by $\prod_i f_i(a_i)$ and apply
Cauchy--Schwarz in all four marks. The endpoint sums factor into
the stated $g_i$. Free exhaustion at fixed supports gives the
infinite-volume statement by convergence of the spin moments.
\end{proof}

\subsection{A volume average}

\begin{proof}[Proof of Theorem~\ref{cor:integratedonebubble}]
Take all $f_i$ and $b$ to be indicators of the same cube $V$.
Then $g_i(z)=h_V(z)=\sum_{a\in V} G(a,z)\le\chi$.
For fixed $r$, outside an $r$-thick boundary layer $h_V$ is at
least the pair sum over the radius-$r$ cube. The boundary layer
has vanishing volume fraction as $V$ grows. Taking $r$ to
infinity gives $|V|^{-1}\sum_{z\in V}h_V(z)^4\to\chi^4$.
Each of the twelve terms in the diagram on the right of
\eqref{eq:fourcurrentdiagram} is bounded by $|V|B\chi^4$.
The sign $-U_4\ge0$ follows from the meeting identity in the proof
of \eqref{eq:fourcurrentdiagram}. Translation invariance therefore gives
$-U_4(\mathbf1_V,\mathbf1_V,\mathbf1_V,\mathbf1_V)\le |V|D_4$.
Divide by $|V|^2$ and take the limit. We get
\[
         \chi^8\le 6\kb D_4 B\chi^4,\qquad
         \frac{1}{6\kb}=\frac{3-\sqrt3}{4}.
\]
The argument also applies on a finite translation-invariant torus with the full vertex set
as $V$, for its finite-volume $\chi,B,D_4$.
\end{proof}

\section{Two-point inputs and the choice of radii}\label{sec:choice}

We return to the critical model on $\Z^3$ and use the two-site
inequality \eqref{eq:transport}. The susceptibility in
Theorem~\ref{cor:integratedonebubble} is infinite here.
Constants denoted by $C$ may increase from line to line.

\paragraph{Bulk estimates.}
By \cite[Corollary~1.5 and Proposition~B.1]{ads} the bulk state is
unique for $0\le\beta\le\beta_c$. We use the spatial comparisons,
positive transfer moments and sliding susceptibility estimate
of \cite[Propositions~5.1, 5.3 and Theorem~5.6, (5.24)]{adc}.
They give
\begin{equation}
 G_c(\|x\|_1 e_1)\le G_c(x)\le G_c(|x|e_1)
 \le C X_{|x|}/|x|^3\quad(x\ne0),\qquad
 X_t/X_s\le C(t/s)^2\quad(t\ge s\ge1).                     \label{eq:slide}
\end{equation}
For the last spatial bound sum the axial lower comparison in the
$\ell^1$ ball of radius $|x|$. For each finitely supported real
transverse test $b$, of either sign, (5.16)--(5.17) give a finite
positive measure $\lambda_b$ such that
\[
  \sum_{x,y\in\Z^2} b_x b_y G_c((n,x-y))
         =\int_{[0,1]} r^n\,\lambda_b(\dd r)\qquad(n\ge0),
\]
where the integrand at $n=0$ is one. In particular the axial pair
is log convex. For the passage to criticality each individual spin
moment increases to its critical value. Indeed the free moment is
a supremum of continuous increasing finite-volume moments. For a
signed $b$ we pass to the limit term by term. The masses of the
transfer measures are bounded at fixed $b$, so a weakly convergent
subsequence on $[0,1]$ gives the critical representation, including
$n=0$. For a single site, monotonicity follows from $0\le r\le1$
and log convexity from Cauchy--Schwarz.

We also have $X_s\ge cs$ for $s\ge1$. Indeed
\cite[Corollary~5.8, (5.39)]{adc}, with $\xi(\beta_c)=\infty$
as stated after (1.19) there, gives $G_c(x)\ge c|x|^{-2}$
for $x\ne0$. Each integer shell $|x|=m\ge1$ contains at least
$cm^2$ sites.

\paragraph{Rows on a fixed box.}
Along any sequence for which some fixed annulus
$bR\le |x|\le BR$ carries at least $cX$ pair mass, $0<b<B$,
\begin{equation}
    G_c(x)\ge c_L g\qquad (|x|\le L R)                     \label{eq:floor}
\end{equation}
for every fixed $L$. In fact the decreasing axial pair is at least
$c'g$ at $\lfloor bR\rfloor$, and at most $C_b g$ at
$\lfloor bR/2\rfloor$ by \eqref{eq:slide}. Up to the first radius
use monotonicity. Beyond it, the secant through these two values
of the logarithm gives a lower bound by convexity, with slope
at least $-C_b/R$. Apply the spatial comparison out to axial
distance $\lceil 3LR\rceil$. Thus on any fixed
rescaled box each prescribed row $G_c(F_i,x)$ is at least $cX$.
All bounded tests supported in fixed boxes have absolute rows at most
$CX$ there.

\paragraph{From four sites to a whole block.}
We now use both observation sites to pass from a single quartet
to an entire block. Fix $K,L>0$ and put
\[
 d_R(K)=g^{-2}\min_{\operatorname{diam}\{x_1,x_2,x_3,x_4\}\le KR}
                    J_c(x_1,x_2,x_3,x_4),\qquad
 V=\Lambda_{\lceil LR\rceil},\qquad Y=\one_V .
\]
By translation the minimum has a representative with $x_1=0$.
On any sequence with \eqref{eq:floor} we have
\begin{equation}
              J_c(Y,Y,Y,Y)\le C_{K,L}(NX)^2 d_R(K)^{1/4}. \label{eq:block}
\end{equation}
Translate $V$ to a box $V'$ at distances between $R$ and
$C_{K,L}R$ from all four sites of the minimizing quartet.
Let $U=\one_{V'}/|V'|$. Apply \eqref{eq:transport} with
$b(u,v)=U_u U_v$. For singleton arguments each $a_i$ lies
between $cg$ and $Cg$ on $V'$ by \eqref{eq:slide} and
\eqref{eq:floor}. If a singleton is replaced by $U$ the same
upper bound holds by the row sum, and $G_c(U,U)\le Cg$. Thus
when $A_1,A_4$ are the two outside singletons and each of $A_2,A_3$
is either its original singleton or $U$,
\[
      \left(\frac{J_c(U,A_2,A_3,U)}{g^2}\right)^2
            \le C\,\frac{J_c(A_1,A_2,A_3,A_4)}{g^2}.
\]
Indeed the two exterior rows give a factor at least $c g^4$
after squaring on the left of \eqref{eq:transport}. On the right
the four rows cost at most $C g^4$, and averaging the two edges
costs $G_c(U,U)^2\le Cg^2$. Use the inequality twice, putting
the two remaining sites outside in the second application. Translate the whole resulting block back
and use $|V|^4g^2\le C(NX)^2$ to obtain \eqref{eq:block}.

\paragraph{Choice of radii.}
There are two useful types of radii. On the first, we sum a
geometric series of squared correlations down to a single site.
On the second, we impose lower bounds on smaller as well as
larger cubes, leaving the small-scale bubble uncontrolled.
The choice $3/2<13/8<7/4<2$ leaves room both for summability of
the squared pair and for a contradiction with quadratic growth.
The spatial comparisons in \eqref{eq:slide} also use the coordinate
reflections and permutations of the cubic lattice.
Let $\mathcal R$ consist of $R=2^j$, $j\ge0$, satisfying at least
one of two conditions. The first is
\begin{equation}
 X_{2^i}/2^{13i/8}\le X_R/R^{13/8}\qquad(0\le i\le j).
                                                                \label{eq:record}
\end{equation}
The second is the two-sided lower estimate
\begin{equation}
 X_{sR}/X_R\ge
 \begin{cases}s^{7/4}&1/R\le s\le1,\\s^{1/2}&s\ge1\end{cases}
            \qquad(s\in2^{\Z}).                              \label{eq:scales}
\end{equation}
If the quantities on the left of \eqref{eq:record} are unbounded
there are arbitrarily large records. Otherwise put
$u_j=\log_2 X_{2^j}$. For $n\to\infty$ choose an integer
minimizer $j\ge0$ of
\[
              u_j-\tfrac98 j+\tfrac58 |j-n|.
\]
It exists since for $j\ge n$ the expression is at least
$j/2-5n/8-C$. For $j\le n$ the expression equals
$5n/8+u_j-7j/4$. Comparing with $j=n$ gives
$-3j/4-C\le u_j-7j/4\le C-n/8$, so $j\ge n/6-C$ in this case.
Thus the minimizers tend to infinity. Comparison with $j+l\ge0$
and the triangle inequality give $u_{j+l}-u_j\ge 9l/8-5|l|/8$,
which is \eqref{eq:scales}.

On \eqref{eq:record}, $X_s\le C(s/R)^{13/8}X$ for $1\le s\le R$
by rounding up. Since $X_{R/2}\le2^{-13/8}X$ for $R\ge2$,
the annulus $R/2<|x|\le R$ carries at least $X/2$. Moreover
$\sum_{|x|\le CR}G_c(x)^2\le C'X^2/N$ by \eqref{eq:slide}
and summation of the geometric series with exponent $2(13/8)-3>0$.
Indeed the shell $s/2<|x|\le s$ costs at most $C X_s^2/s^3$
for $1\le s\le R$, and larger shells up to a fixed multiple of
$R$ are controlled by \eqref{eq:slide}.
The term at zero is covered since \eqref{eq:record} includes $i=0$.
In \eqref{eq:transport} take the minimizing sites as $A_i$ and
$b(u,v)=\one_{V'}(u)\one_{\{u=v\}}$ with $L=1$ as above.
Since $J_c(A_2,u,A_3,u)=a_2(u)a_3(u)$ the left side is at least
$c N^2 g^8$. The diagram multiplying $J_c$ on the right is at
most $C N g^4\sum_{|x|\le CR}G_c(x)^2\le C' X^2g^4$.
Division gives $J_c\ge cN^2g^4/X^2=cg^2$, proving
\eqref{eq:point} on the record radii.

\paragraph{A limiting pair measure.}

\begin{lemma}\label{lem:cone}
Every diverging sequence satisfying \eqref{eq:scales} has a
subsequence on which
\begin{equation}
 \mu_R=X^{-1}\sum_{x\in\Z^3}G_c(x)\delta_{x/R}
              \longrightarrow \mu=\alpha\delta_0+k(x)\,\dd x
                                                               \label{eq:mu}
\end{equation}
vaguely and as tempered distributions. Here $k$ is locally
integrable, positive almost everywhere, bounded on compact annuli,
and $k(x)\le C/|x|$ when $|x|\ge1$. For dyadic $s>0$,
\begin{equation}
 \mu([-s,s]^3)\ge
 \begin{cases}s^{7/4}&0<s\le1,\\s^{1/2}&s\ge1.\end{cases}     \label{eq:cone}
\end{equation}
The floor \eqref{eq:floor} holds on this sequence.
\end{lemma}
\begin{proof}
By \eqref{eq:scales} the mass in the shell from $R$ to $4R$
is at least $X$ in spin units, giving \eqref{eq:floor}.
By \eqref{eq:slide}, the measures have uniformly bounded mass on
compact sets and at most quadratic growth at infinity. On annuli
away from zero their lattice masses times $N$ are bounded above,
and bounded below by \eqref{eq:floor}. For $|x|\ge R$ the upper
bound on $G_c(x)/g$ is $CR/|x|$. Vague subsequential compactness
and comparison with lattice Riemann sums bound the limit above
and below by multiples of Lebesgue measure on each compact annulus.
Thus any singular part is supported at zero, giving \eqref{eq:mu}.
Positive-radius cube boundaries are null, so \eqref{eq:cone} passes
to the limit. The growth bound gives convergence on Schwartz tests.
\end{proof}

\section{Convergence of linear prediction from a shell}
\label{sec:prediction}

Suppose \eqref{eq:point} fails for some fixed $K$. We have proved
the estimate on \eqref{eq:record}, so there are diverging radii
satisfying \eqref{eq:scales} with $d_R(K)\to0$. Pass to the
subsequence of Lemma~\ref{lem:cone}. In particular
$J_c(Y,Y,Y,Y)=o((NX)^2)$ for every fixed $L$ by \eqref{eq:block}.
We keep this subsequence fixed until the contradiction in
Section~\ref{sec:inverse}.

Use $\widehat f(q)=\int e^{-iq\cdot x}f(x)\,\dd x$
and frequency measure $\dd q/(2\pi)^3$. The continuum scalar product
is
\[
 (f,h)_\mu=\int \mu(\dd z)\int f(x)h(x+z)\,\dd x
       =\lim_R\frac{G_c(f_R,h_R)}{NX} .
\]
The last equality follows by uniform convergence of the inner
Riemann sums on each compact set. It also holds for varying
tests converging uniformly with common compact support to continuous
functions. We work with real tests and use complex conjugation in
the first slot for Fourier calculations.

\subsection{A spectral bound for signed coefficients}

Convergence of covariances on fixed smooth tests gives only one
direction of a prediction estimate. In the other direction the
optimizing predictor may oscillate on the lattice and have very
large coefficients. The next lemma gives control after smoothing,
uniformly over those predictors.

\begin{lemma}\label{lem:smooth}
The Fourier transform of $\mu$ has a density $w$ satisfying
\begin{equation}
             w(q)\ge c\prod_{i=1}^3(1+q_i^2)^{-1}
             \quad\text{almost everywhere}.                \label{eq:spec}
\end{equation}
Fix $\eta>0$ and a smooth nonnegative averaging kernel of
integral one supported in $[-\eta,\eta]^3$ before sending $R$
to infinity. Let $\rho_{\eta,R}$ be its sampling on $R^{-1}\Z^3$
divided by the lattice sum, which is asymptotic to $N$.
Then for all large $R$ and finitely supported real coefficients $b$,
\begin{equation}
  N^{-1}\|\rho_{\eta,R}*b\|_{\ell^2}^2
       \le C_\eta\,G_c(b,b)/(NX).                            \label{eq:smooth}
\end{equation}
\end{lemma}
\begin{proof}
Fix $0<\beta<\beta_c$. The correlation length is finite
\cite[(1.19) and the subsequent discussion]{adc}. Thus the axial
pair decays exponentially, and the spatial comparison (5.3) there
gives absolute convergence of the Fourier series of $G_\beta$. Put
\[
  \mu_{\beta,R}=X^{-1}\sum_x G_\beta(0,x)\delta_{x/R},
  \qquad w_{\beta,R}(q)=\widehat G_\beta(q/R)/X,\qquad
  \mathbb T_R=[-\pi R,\pi R]^3 .
\]
The denominator $X$ is always critical. In our frequency convention
$\mu_{\beta,R}$ has Fourier transform with periodic density
$w_{\beta,R}$. At fixed transverse frequency, this density decreases
with $|q_i|$, while its product with $\sin^2(q_i/(2R))$ increases
with $|q_i|$, for $|q_i|\le\pi R$. These are the two comparisons
of \cite[Proposition~5.4(1,2)]{adc}, applied below criticality in
each direction by cubic symmetry. Changing coordinates successively
gives, for $p,q\in\mathbb T_R$ off the coordinate planes,
\begin{equation}
  w_{\beta,R}(q)\ge w_{\beta,R}(p)\prod_i
      \min\{1,\sin^2(p_i/(2R))/\sin^2(q_i/(2R))\}.
                                                             \label{eq:compare}
\end{equation}

At fixed $R$, $\mu_{\beta,R}$ tends to $\mu_R$ on Schwartz tests
as $\beta\uparrow\beta_c$ by dominated convergence.
The transforms therefore converge as tempered distributions, first
in $\beta$ and then in $R$, to the transform of $\mu$. All these
transforms are positive measures. The nonzero limiting measure
charges no coordinate plane. Indeed, multiply it by
$|\widehat b|^2$ for a compact smooth test $b$. The resulting
finite measure has Fourier transform tending to zero along each
axis at infinity, by the distant decay of $\mu$ convolved with
$b*\widetilde b$, $\widetilde b(x)=b(-x)$. Ces\`aro averaging
along that axis gives the mass of the perpendicular coordinate
plane by dominated convergence. Varying $b$ proves the assertion,
since each point has a neighbourhood where some $\widehat b$
is nonvanishing.

Choose a nonnegative smooth frequency test supported in a compact
box away from all three planes, with strictly positive integral
against the limit. Its integrals against $w_{\beta,R}$ are bounded
above and below by fixed positive constants for $R$ large and
$\beta$ sufficiently close to criticality depending on $R$.
Use this test to average over $p$ in \eqref{eq:compare}.
Since $|\sin(z/(2R))|\asymp |z|/R$ for $|z|\le\pi R$, we get
\[
                w_{\beta,R}(q)\ge c\prod_i(1+q_i^2)^{-1}
\]
almost everywhere on $\mathbb T_R$. Averaging the reversed
comparison gives a uniform upper bound on any fixed compact set
off the planes. Both bounds pass to the iterated limit on
nonnegative compact smooth tests there. This gives an ordinary
density off the planes, and the excluded plane masses prove
\eqref{eq:spec} on the whole space.

Finally write $\widehat b_R(q)=\sum_x b_x e^{-iq\cdot x/R}$
for the scaled Fourier series of lattice coefficients. Then
\[
 \frac{G_\beta(b,b)}{NX}=
  \frac{1}{N^2}\int_{\mathbb T_R}
                |\widehat b_R(q)|^2 w_{\beta,R}(q)\,\frac{\dd q}{(2\pi)^3}.
\]
Choose $i$ with $|q_i|=|q|$. The discrete multiplier $m(q)$ of
$\rho_{\eta,R}$ has modulus at most one. Taking three differences
in direction $i$ gives
$|2\sin(q_i/(2R))|^3|m(q)|\le\|\Delta_i^3\rho_{\eta,R}\|_1
\le C_\eta R^{-3}$ by smoothness and the sampling normalization.
Thus $|m(q)|^2\le C_\eta(1+|q|)^{-6}\le C'_\eta w_{\beta,R}(q)$
for $\beta$ sufficiently close to $\beta_c$. Lattice Plancherel
gives the same integral with $|m|^2$ in place of $w_{\beta,R}$
for $N^{-1}\|\rho_{\eta,R}*b\|_{\ell^2}^2$. Let $\beta$ increase
to $\beta_c$ at this fixed $R$ to obtain \eqref{eq:smooth}.
\end{proof}

\subsection{Exact prediction and observation noise}

Let $\cH$ be the completion of $C_c^\infty(\R^3)$ in this covariance
norm. For a fixed closed axis-parallel cube of positive side let
$\Gamma$ be its boundary. Put
\[
  U_h=\{x:\operatorname{dist}_\infty(x,\Gamma)<h\},\qquad
  S=S_{R,h}=\{i\in\Z^3:i/R\in U_h\}.
\]
Let $\Pi_h$ project in $\cH$ onto the closure of
$C_c^\infty(U_h)$ and $\Pi_{R,h}$ project in the bulk spin space
onto the linear span of the spins in $S$.

The observations have the form $\sigma_i+\epsilon_i$, $i\in S$,
where the noises are centred, independent of one another and of
the spins, with variance $X/t$. A predictor with coefficients
$b_i$ has error variance $G_c(f_R-b,f_R-b)+(X/t)\sum_i b_i^2$.
Only this quadratic objective is used. At $t=\infty$ we observe
the spins exactly. Linear prediction always means orthogonal
projection onto a linear span, with no Gaussian assumption.

\begin{lemma}\label{lem:project}
For $f\in C_c^\infty(\R^3)$, at every continuity point $h>0$ of the
increasing function $\|\Pi_h f\|_\mu^2$,
\begin{equation}
 \|\Pi_{R,h}\sigma(f_R)\|_2^2/(NX)
                    \longrightarrow \|\Pi_h f\|_\mu^2.        \label{eq:project}
\end{equation}
At such $h$ the excess of the minimum of
\[
  \frac{G_c(f_R-b,f_R-b)}{NX}+\frac{\|b\|_{\ell^2}^2}{Nt},
                   \qquad \operatorname{supp} b\subset S ,
\]
over the minimum with the penalty omitted tends to zero in the
order $\lim_{t\to\infty}\limsup_R$.
\end{lemma}
\begin{proof}
Testing any fixed smooth predictor supported in $U_h$ gives the
upper limit bound on the minimum error without penalty. For the
reverse, take an optimal lattice predictor $b$ and convolve its
coefficients twice with $\rho_{\eta,R}$. Convolution contracts
the bulk spin norm by translation invariance. Smoothing $f_R$
twice changes it by at most $C\eta$ in spin norm divided by
$\sqrt{NX}$, using the bounded rows and smoothness. Hence the
normalized error norm for the smoothed predictor is at most the
optimal norm plus $C\eta$.

After one smoothing the normalized counting norm is bounded by
$C_\eta$ by \eqref{eq:smooth}, since $G_c(b,b)\le G_c(f_R,f_R)$.
The second convolution is sampled from a smooth function on the
scaled lattice, obtained by allowing the centre of the normalized
bump to vary continuously and keeping its lattice normalization
fixed. More explicitly, if $\varrho_\eta$ is the fixed smooth
kernel and $b'=\rho_{\eta,R}*b$, the extending function is
\[
   x\longmapsto
      \frac{\sum_j b'_j\varrho_\eta(x-j/R)}
           {\sum_j\varrho_\eta(j/R)} .
\]
Its derivatives of each fixed order are uniformly bounded at
fixed $\eta$. The differentiated bump has counting norm
$O_\eta(\sqrt N)$ on every translate, as does $b'$, and the
denominator is asymptotic to $N$. Its support lies in the closed
$2\eta$ enlargement of $U_h$. Extract a smooth limit on a subsequence
attaining the lower limit of optimal errors. This gives a continuum
predictor in $U_{h+3\eta}$ with error norm at most that lower limit
plus $C\eta$. Let $\eta$ decrease to zero and use continuity.
This proves \eqref{eq:project}. For the penalty, a fixed smooth
predictor approximating the continuum minimum has uniformly
bounded $\|b\|_{\ell^2}^2/N$ and is admissible at every large $R$.
Use it first, then increase $t$ and improve the approximation.
\end{proof}

\section{Exact observations and the atom at zero}\label{sec:hard}

On a finite graph at zero field use dimensionless nonnegative
couplings $K_e$ and let $G$ denote its spin matrix. Keep a fixed
set of sites $V$ containing all tests, observations and varied bond
ends, and compress matrices to $V$. With $E$ the diagonal indicator
of $S\subset V$ put
\[
 P_t=(G^{-1}+tE/X)^{-1},\qquad
 P_\infty=G-G_{\cdot S}(G_{SS})^{-1}G_{S\cdot}.
\]
Full support of the finite spin law makes $G$ and hence $P_t$
positive definite for finite $t\ge0$. The matrix $P_\infty$ is
positive semidefinite and vanishes on vectors supported in $S$.
For a graph with deleted vertices first restrict to its surviving
sites, then extend the matrices by zero. In particular
$P_t=(I+tGE/X)^{-1}G$ also holds after extension. The minima of
Lemma~\ref{lem:project}, with $G$ in place of $G_c$, are
$P_t(f_R,f_R)/(NX)$ and $P_\infty(f_R,f_R)/(NX)$. Indeed at precision $t$ the
normal equation for the minimizing $b$ is
$b=(t/X)EG(f_R-b)$. Therefore $G(f_R-b)=P_t f_R$ and the
unnormalized minimum is $G(f_R,f_R-b)$. At zero noise the normal
equation is $(G(f_R-b))_S=0$, giving the Schur complement above.
All derivatives below hold $X$ fixed at its critical bulk value.

\begin{proposition}\label{prop:hard}
Increasing bonds with at least one end in $S$ decreases $P_\infty$
in positive semidefinite order. For a single such bond $e=uv$ and
a real vector $f$ write $M_e=\partial_{K_e}G$. Then
\begin{align}
 \partial_{K_e}P_\infty(f,f)&=-2J(u,v,W,W)\le0,              \label{eq:hard}\\
 \partial_{K_e}P_t(f,f)&=M_e(W_t,W_t),
              \qquad W_t=f-(t/X)E P_t f,                  \label{eq:soft}
\end{align}
where $W$ is $f$ less its optimal exact predictor.
\end{proposition}
\begin{proof}
In either minimum the derivative of the optimal coefficients
contributes zero by the normal equation. In the exact problem
$(GW)_S=0$, and
\[
 M_e(W,W)=2G(u,W)G(v,W)-2J(u,v,W,W).
\]
The product vanishes since one end is in $S$.
By \cite[Corollary~1.3]{dss}, the covariance of $u,v$
in the real field $sW$ is maximal at $s=0$, also for signed $W$.
The covariance is the mixed $u,v$ field derivative of the
logarithm of the partition function. Its second derivative in $s$
at zero is $U_4(u,v,W,W)\le0$. This proves
\eqref{eq:hard}. In the penalized problem the normal equation
gives the predictor $(t/X)E P_t f$, proving \eqref{eq:soft}.
\end{proof}

Take the critical graph $D_1$ on a large free box. Delete all
bonds between the sites in the scaled closed cube and its complement
to form $D_0$. Restore precisely those bonds along an increasing
piecewise linear path. For each fixed $h>0$, all varied bonds have
both ends in $S_{R,h}$ once $R>1/h$. Use superscripts for the
graphs of the residuals and write $G_i$ for their pairs.

\begin{corollary}\label{cor:atom}
In \eqref{eq:mu}, $\alpha=0$. In particular, along the
subsequence of Lemma~\ref{lem:cone},
\begin{equation}
             \lim_{\rho\downarrow0}\limsup_R
                        X_{\lfloor\rho R\rfloor}/X=0 .      \label{eq:tight}
\end{equation}
\end{corollary}
\begin{proof}
Choose nonnegative nonzero smooth $f,g'$ supported strictly
inside and strictly outside the cube, respectively. Write
$p=f+g'$. The exact comparison and disconnection give
\[
 P_\infty^{D_1}(p_R,p_R)\le P_\infty^{D_0}(p_R,p_R)
 \le G_0(f_R,f_R)+G_0(g'_R,g'_R)
 \le G_1(f_R,f_R)+G_1(g'_R,g'_R)
\]
by Griffiths' inequality. Thus the projection energy of $p_R$
at $D_1$ is at least $2G_1(f_R,g'_R)$. Take free exhaustion
at fixed $R$ first. The observation set is finite and its bulk
Gram matrix is invertible by full support of each finite marginal.
Indeed, conditional on all spins outside a finite set, each assignment
inside has a uniformly positive lower bound depending only on the
set and the finite sum of couplings of its incident edges.
By Lemma~\ref{lem:project},
\[
                 \|\Pi_h p\|_\mu^2\ge 2(f,g')_\mu>0
\]
at every continuity point. Strict positivity follows from $k>0$
almost everywhere. If $\alpha>0$, a predictor $b$ supported
in $U_h$ satisfies
\[
 \|b\|_\mu^2\ge(\alpha-o(1))\|b\|_{L^2}^2,\qquad
 |(p,b)_\mu|\le C |U_h|^{1/2}\|b\|_{L^2}
\]
as $h\downarrow0$. Indeed $k$ restricted to the bounded difference
region is integrable, so
$\sup_{x\in U_h}\int_{U_h} k(y-x)\,\dd y=o(1)$ by absolute
continuity of its integral. Apply the row bound and the boundedness
of $\mu*p$ there. The projection energy must tend to zero,
a contradiction. This argument bounds the full norm of a signed
predictor. It uses only a small absolute row sum for the restriction
of $k$ to $U_h\times U_h$ and requires no positivity of its
quadratic form. Now \eqref{eq:tight} follows from convergence
on each fixed cube.
\end{proof}

\section{The loss at an endpoint of a current component}\label{sec:end}

Fix the cube and $h$. Choose $L$ large enough that $V=\Lambda_{\lceil LR\rceil}$
contains the test supports and the shell $S=S_{R,h}$ with a margin
of $2R$. Set $Y=\one_V$. Constants may depend on $L$ and we may enlarge $L$ by any
fixed factor. Take the free exhaustion large enough
to contain this box. Use $G$ at the current interpolation parameter,
and $M_e=\partial_{K_e}G$ before multiplying by the path increment.
The underlying graph always includes all sites of $V$. Deleted
graphs below have the zero extension convention, even for a
repeated label. All $o(1)$ estimates below are on the sequence
of Lemma~\ref{lem:cone}, uniformly in the finite exhaustion.

The derivative of a pair is a sum of weights of two disjoint
marked components. Exposing the first puts the second on a smaller
graph. Section~\ref{sec:soft} will require control of the covariance
lost at the actual endpoint of the second component, beyond control
of the average loss over the box.

\subsection{The cancellation at a repeated label}

For each orientation $(u,v)$ of $e$, mark the component $C$ of $u,a$
in the $ua,0$ law. Write $H$ for the graph left on its complement,
$B=G_H$ and $D_C=G-B$. Write $\sum_{u,v}$ for the sum over the
two orientations. Here and in the next two sections $B$ denotes the pair matrix
of a depleted graph. The scalar bubble of Theorem~\ref{cor:integratedonebubble}
will no longer occur.

\begin{lemma}[Response of a pair and a fourth cumulant]\label{lem:bond}
On a finite zero-field ferromagnetic graph,
\begin{align}
 M_e(a,z)&=\sum_{u,v}G(u,a)\E^{ua,0}B(v,z),                  \label{eq:bond}\\
 \partial_{K_e}J(a,z,w,b)
 &=\sum_{u,v}G(u,a)\E^{ua,0}
 \left[J_H(v,z,w,b)+\sum_{\rm cyc}B(v,z)D_C(w,b)\right],
                                                               \label{eq:four}
\end{align}
where the cycle is over $(z,w,b)$, with multiplicities.
\end{lemma}
\begin{proof}
The first identity weights
the two ordinary currents of sources $ua,vz$ on the event that
their two marked components are disjoint. Indeed, sum over the
vacant cut of $C$ and insert $vz$ on the complement, replacing
one vacuum partition there by the sourced partition. The exterior
has the $vz,0$ law, with the colours interchanged as necessary.
We can also expose the $vz$ component first.

We detail a way to obtain both derivatives with consistent
normalization. For real fields $h'$ put
\[
 \Phi_D(h')=\left\langle\exp\Big(\sum_{i\in D}h'_i\sigma_i\Big)
                    \right\rangle_{D,0},\qquad
 m_D(v;h')=\partial_{h'_v}\log\Phi_D(h').
\]
Here $D$ denotes the full interpolation graph. On a smaller graph
$H$ we use the same fields restricted to the remaining spins and
set means at deleted vertices to zero. First take $h'_i\ge0$.
Adjoin a spin at a new vertex $\star$ with couplings $h'_i$
to the original vertices. Conditional on $\sigma_\star=1$ the
old spins have the desired field. Invariant products under a
global sign flip have the same law without conditioning. Thus
$\partial_{h'_a}\langle \sigma_u\sigma_v\rangle_{D,h'}$
is the covariance on the augmented graph of
$\sigma_u\sigma_v$ and $\sigma_a\sigma_\star$.

On any zero-field graph this covariance equals the sum, over
the two crossed pairings, of the pair product minus the meeting
weight $J(u,v,a,\star)$. This follows from \eqref{eq:definition}
and \eqref{eq:meet}. Each difference is the weight of disconnection
for its pairing. Consequently
\begin{equation}\label{eq:ghost}
 \partial_{h'_a}\langle\sigma_u\sigma_v\rangle_{D,h'}
 =\sum_{u,v}G(u,a)\E^{ua,0}
   \left[m_H(v;h')\left(\frac{\Phi_H(h')}{\Phi_D(h')}\right)^2\right].
\end{equation}
Indeed, let $T_{ij}(A)$ be the unnormalized two-current weight
on the graph induced by $A$, with sources $ij,0$, both marks
present and all of $A$ connected. Expose $C=A$ on disconnection
from $v\star$. No occupied ghost edge touches $A$. With
$H=D\setminus A$, its weight in this orientation is
\[
 \frac{T_{ua}(A) Z_H^2\Phi_H(h')^2 m_H(v;h')}
      {Z_D^2\Phi_D(h')^2}
 =G(u,a)\PP^{ua,0}(C=A)\,
       m_H(v;h')\left(\frac{\Phi_H(h')}{\Phi_D(h')}\right)^2 .
\]
Here the two exterior partitions differ by the insertion of
$v\star$ in one of them. The weight vanishes for $v\in A$.

Both sides of \eqref{eq:ghost} are real analytic near zero on a
finite graph. Equality on the positive orthant thus determines all
derivatives at zero. Neither $\Phi_H$ nor $m_H$ depends on the
fields on $A$. The mean is odd, with first derivative $B(v,\cdot)$
and third derivative $-2J_H(v,\cdot,\cdot,\cdot)$ at zero.
The squared quotient is even, equals one at zero and has Hessian
$2(B-G)=-2D_C$, by logarithmic differentiation.
Since the bond expectation is the $K_e$ derivative of the log
partition function, differentiating \eqref{eq:ghost} once at $z$
gives \eqref{eq:bond}. Differentiating at $z,w,b$ and multiplying
by $-1/2$ gives \eqref{eq:four}. The three choices of a single
derivative on the mean yield the cyclic sum.
\end{proof}

The following comparison is the fourth-order case of the theorem
of Camia, Jiang and Newman \cite[Theorem~1]{cjn}. See their
unrefereed correction \cite[Theorem~1 and (15)]{cjner} for the
general even-order result and a related component expansion.
We include the argument needed here.

\begin{lemma}[Monotonicity]\label{lem:mono}
For site arguments $J$ is nondecreasing in each ferromagnetic coupling.
In particular $0\le J_D\le J_c$ entrywise on every finite subgraph
of the critical lattice with weakened bonds and deleted sites.
\end{lemma}
\begin{proof}
Every term in \eqref{eq:four} is nonnegative by Griffiths'
inequality and \eqref{eq:meet}. Integrate the derivative on a
fixed vertex set. To enlarge that set, first restore each missing
vertex $x$ as an isolated spin. By independence, mixed cumulants
with this spin vanish, while $J(x,x,x,x)$ increases from zero
under our deletion convention to one. Increase all bonds to their
critical values and pass to the free limit.
\end{proof}

\begin{lemma}\label{lem:repeat}
At every parameter, for all labels including coincidences,
\begin{equation}
 \sum_{u,v}G(u,a)\E^{ua,0}
 \big[B(v,z)D_C(z,w)+B(v,w)\one_{\{z\in C\}}\big]
                       =G(a,z)M_e(z,w).                   \label{eq:repeat}
\end{equation}
\end{lemma}
\begin{proof}
In \eqref{eq:four} use the list $(a,z,z,w)$.
The left side is $M_e(a,z)G(z,w)+G(a,z)M_e(z,w)$, since
$J(a,z,z,w)=G(a,z)G(z,w)$. On the right,
$J_H(v,z,z,w)=B(v,z)B(z,w)$, also at a removed site. Combine
this term with one of the two copies of $B(v,z)D_C(z,w)$.
By \eqref{eq:bond} they sum after averaging to $M_e(a,z)G(z,w)$.
Cancel this term and use $D_C(z,z)=\one_{\{z\in C\}}$.
\end{proof}

\subsection{The integrated law and diffuse losses}

Form a positive measure on the parameter, oriented bond, two
endpoints and component by
\begin{equation}
 \int F\,\dd\nu=
 \frac1{NX}\sum_e\int \dd K_e\sum_{u,v}\sum_{a,z\in V}
 G(u,a)\E^{ua,0}\!\left[B(v,z)F(e,u,v,a,z,C)\right].
                                                               \label{eq:law}
\end{equation}
Extend it, when needed, by drawing the second component $C'$ of
$v,z$ in the $vz,0$ law on $H$. As observed above, this is the
joint law on disconnection, so exchange of $(u,a,C)$ with
$(v,z,C')$ preserves it. Indeed, writing $Z(D)=Z_D$ and using
the weights $T_{ij}$ above, for disjoint sets $A,A'$ the weight
of $C=A,C'=A'$ at fixed labels and orientation, before the common
integration factor, is
\[
 \frac{T_{ua}(A)\,T_{vz}(A')\,
           Z(D\setminus(A\cup A'))^2}{Z(D)^2}.
\]
All bonds leaving either component have zero count. This
factorization proves the exchange assertion even for singletons.
Write $\Delta=G_1-G_0$.
The marginal at $a,z$ is $\Delta(a,z)/(NX)$ by \eqref{eq:bond}.
Its mass at each $z$ is at most $C/N$ and the total mass at most $C$.
Put
\[
      \ell_C(w)=D_C(w,Y)/X,\qquad p_C(w)=B(w,Y)/X .
\]
Both lie in $[0,C]$. The positive contribution $B(v,z)D_C(w,b)$
in \eqref{eq:four} gives, for every deterministic kernel $r\ge0$,
\begin{equation}
 \int\sum_{w\in V}r(z,w)\ell_C(w)\,\dd\nu
  \le \frac1{NX^2}\sum_{z,w\in V}r(z,w)J_c(Y,Y,z,w).        \label{eq:off}
\end{equation}
Here we integrated, discarded the nonnegative initial fourth deficit
and applied Lemma~\ref{lem:mono} at the end. Keeping the first
term of \eqref{eq:repeat} instead gives
\begin{equation}
 \int\one_{\{z=z_0\}}D_C(z_0,w)\,\dd\nu
  \le\frac{G_c(z_0,Y)}{NX}\,\Delta(z_0,w)
  \le \frac{C}{N}\Delta(z_0,w).                             \label{eq:diag}
\end{equation}
In \eqref{eq:diag} we first bounded the factor $G(a,z_0)$ on
the right of \eqref{eq:repeat} by the bulk pair and summed over
$a$. The remaining derivative $M_e(z_0,w)$ integrates exactly to
$\Delta(z_0,w)$. The estimate \eqref{eq:off} with $w=z$ would
only use $J_c(Y,Y,z,z)=G_c(Y,z)^2$.

We use the uniform estimate
\begin{equation}
 \xi_R:=\sup_{i\in V} X^{-3}\sum_{l\in V}
               G_c(i,l)J_c(i,l,Y,Y)\longrightarrow0 .       \label{eq:noise}
\end{equation}
To see this, translate $i$ by every $\tau\in\Lambda_{\lceil R/2\rceil}$.
There are at least $N$ such translations, and
$(\tau,l)\mapsto(i+\tau,l+\tau)$ is injective. Enlarge $V$ by
$R$ in each direction in \eqref{eq:block} and use nonnegativity
to get $\sum_{l\in V}J_c(i,l,Y,Y)=o(NX^2)$ uniformly in $i$.
For $|l-i|>\rho R$ use $G_c(i,l)\le C_\rho X/N$. For the rest,
pair $i$ with one copy of $Y$ and $l$ with the other in the
meeting formula. Then $J_c(i,l,Y,Y)\le G_c(i,Y)G_c(l,Y)\le CX^2$,
and \eqref{eq:tight} applies. Thus for $r=1/N$ and
$r(z,w)=G_c(z,w)/X$ the two respective right sides of
\eqref{eq:off} satisfy
\[
   \frac{J_c(Y,Y,Y,Y)}{N^2 X^2}=o(1),\qquad
   \frac{\sum_{z,w\in V}G_c(z,w)J_c(Y,Y,z,w)}{NX^3}
       \le \frac{|V|}{N}\xi_R=o(1).
\]
Neither estimate yet controls $\int\ell_C(z)\,\dd\nu$.

\begin{lemma}\label{lem:small}
\begin{equation}
             \int\ell_C(z)p_C(z)\,\dd\nu=o(1).              \label{eq:small}
\end{equation}
\end{lemma}
\begin{proof}
Hold fixed the path parameter, oriented bond, $a$ and $C$.
Write $\E_*$ for conditional expectation. The remaining endpoint
has law $B(v,z)/B(v,Y)$ in positive mass cases. Conditional on
$z$, the second component has the marked law on $H$.
If $B(v,Y)=0$ these data have zero weight in $\nu$. Let
$Z=X^{-1}\sum_{w\in C'\cap V}\ell_C(w)$. One-visit switching gives
\[
  \E_* Z
  =\frac{\sum_{w\in V} B(v,w)\ell_C(w)B(w,Y)}{X B(v,Y)}
  =\E_*\big[\ell_C(z)p_C(z)\big].
\]
Use \eqref{eq:visits} on $H$ and discard the subtracted square,
as in the two-visit inequality of \cite{adc}, (A.11)--(A.13).
Summing the two orders gives
\begin{align*}
 \E_* Z^2 &\le
 \frac{2\sum_{w,y\in V} B(v,w)\ell_C(w) B(w,y)\ell_C(y)B(y,Y)}
      {X^2 B(v,Y)}\\
 &\le C\,\E_*\left[\sum_{y\in V}\frac{G_c(z,y)}X\ell_C(y)\right].
\end{align*}
We bounded $\ell_C(w)$ and $B(y,Y)/X$ and retained the
$B(v,w)$ weight. Integrate and apply \eqref{eq:off} and
\eqref{eq:noise}. Cauchy--Schwarz with bounded total mass gives
$\int\ell_C(z)p_C(z)\,\dd\nu\le C\sqrt{\xi_R}$.
\end{proof}

\subsection{Recovering the repeated site from an intact neighbourhood}

\begin{lemma}\label{lem:local}
Suppose the interpolation graph contains an intact critical cube
of radius $m$ about $z$. For $|w-z|\le m/2$,
\begin{equation}
             0\le G_c(z,w)-G(z,w)\le C X_m/m^3.             \label{eq:local}
\end{equation}
\end{lemma}
\begin{proof}
It suffices to use the free cube for the lower comparison. Grow
the rectangle one coordinate at a time by adjoining the next site
plane and the mirror image of the old rectangle beyond it. Alternate
ends at successive rounds through the three coordinates.
Conditionally on the plane spins the two halves are independent
by the nearest-neighbour property. In the old half the conditional
covariance is at most the old free pair by
\cite[Corollary~1.3]{dss} applied to the induced signed field.
By reflection the product of conditional means averages to the
pair with the second site reflected.

For a given coordinate let $d_j$ be the distance from $z$ to
the plane in round $j$, starting at zero. The length in sites
plus one doubles at each enlargement, so
\[
 d_0=d_1=m+1,\qquad d_j=d_{j-2}+2^{j-2}(2m+2)\quad(j\ge2).
\]
Both inner sites have distance at least $d_j-m/2\ge 2^j m/4$
from that plane. By \eqref{eq:slide} the reflected pair costs at
most $C2^{-j}X_m/m^3$. Sum the three increments per round and
exhaust the lattice.
\end{proof}

\begin{proposition}\label{prop:omega}
For the cube cut at fixed $h,L$ the following bound on the
disconnection measure holds uniformly over free boxes containing
$V$ and increasing paths restoring the cut bonds.
\begin{equation}
        \Omega_R:=\int\one_{\{z\in S\}}\ell_C(z)\,\dd\nu=o(1).
                                                               \label{eq:omega}
\end{equation}
\end{proposition}
\begin{proof}
We need to separate a small value of the product
$\ell_C(z)p_C(z)$ into the two possibilities that the lost or
surviving row is small. A small ball around $z$ supplies a lower
bound for their sum. We bound just the \emph{lost part on this
ball} using \eqref{eq:diag}.

Fix $0<\kappa<1$ and let $S_\kappa$ be the sites of $S$ at
distance greater than $\kappa R$ from the cut. Discarding
$S\setminus S_\kappa$ costs at most $C(\kappa+1/R)$ by the endpoint
marginal and the geometry of the six faces. For $z\in S_\kappa$,
the graph $D_0$ contains the intact cube of radius
$\lfloor\kappa R/2\rfloor$ about $z$. Fix $0<\rho<\kappa/10$
and $s=\lfloor\rho R\rfloor$. For every $w\in z+\Lambda_s$,
\eqref{eq:local} gives $\Delta(z,w)\le C_\kappa g$. The pair in the
interpolating graph satisfies, uniformly in its parameter,
\[
 \sum_{w\in z+\Lambda_s} G(z,w)
          \ge X_s-C_\kappa\rho^3 X\ge c\rho^2 X
\]
for $\rho$ small enough depending on $\kappa$, by \eqref{eq:slide}.
The lower constant $c$ is independent of $\kappa,\rho$.
Replace $G$ by $B+D_C$ in the sum, multiply by
$\one_{\{z\in S_\kappa\}}\ell_C(z)/X$ and integrate.
For $z\in S_\kappa$ we have $z+\Lambda_s\subset V$, so the
$B$ term is bounded by $\int\ell_C(z)p_C(z)\,\dd\nu$.
For the $D_C$ term, bound $\ell_C(z)$ by $C$ and sum
\eqref{eq:diag} first over
the $O(\rho^3 N)$ neighbours and then over $z$. This term is
at most $C_\kappa\rho^3$. We obtain
\[
    \Omega_R\le C(\kappa+1/R)
       +C\rho^{-2}\int\ell_C(z)p_C(z)\,\dd\nu+C_\kappa\rho .
\]
Let $R$ tend to infinity, then $\rho$ to zero and finally
$\kappa$ to zero.
\end{proof}

\section{Approximating a covariance row by component erasure}
\label{sec:clock}

The next step approximates a row of a deterministic matrix by
averaging over random deletions. We will apply it after one marked
component has been removed. The mass of the row in that graph
can be arbitrarily small, and the final error must be proportional
to that mass. An error measured only in units of $X$ would not
suffice.

Let $D$ now be \emph{any} finite graph obtained by weakening
or deleting critical bonds and sites. Write $B$ for its pair.
In two independent sourceless currents, erase the entire components
meeting clocks on $S$ up to time $s$. Use independent Poisson clocks
of rate $1/X$ per site. Write $B_s$ for the pair on the remaining
graph and set $L_s=B_s/X$, $Q_s=P_s^D/X$, with compression to $V$.
Here $Q_s$ is deterministic and uses the initial matrix $B$.
Reveal the rings up to time $s$, the erased vertices and both
counts on each edge incident to them. All crossing edges have
zero counts. Conditional on this information the weights factor,
leaving independent sourceless currents on the induced remainder.
Future rings are independent of the revealed information. Thus at
each ring we may draw the next component from fresh vacua on the
remaining graph. In particular, for every $v,z$,
\begin{equation}
    \E B_t(v,z)=B(v,z)\E_D^{vz,0}
                      \exp\{-t|C_{vz}\cap S|/X\},            \label{eq:clock}
\end{equation}
where $C_{vz}$ is the marked component. Indeed fix the set $A$
of sites whose clocks have rung. In two vacua expose all components
meeting $A$. On the remaining vertices insert the pair $vz$ in
one colour, which multiplies the weight by the surviving pair.
Summing over the exposed components now counts exactly the
$vz,0$ allocations with $C_{vz}\cap A=\varnothing$, including
$v=z$. The probability of no ring on that component through time
$t$ is the exponential in \eqref{eq:clock}. This proves the
identity after averaging over the clocks.

\paragraph{The single-jump calculation.}
In a remaining graph denote its pair temporarily by $A$. For a
ring at $l$ let $\Delta_l A$ be the decrement upon removing the
double-vacuum component of $l$, zero if $l$ is absent. Uniformly
in that graph,
\begin{equation}
 \E_l\Delta_l A=A_{\cdot l}A_{l\cdot},\qquad
 \E_l[(\Delta_l A\,Y)_i^2]\le A(i,l)J_A(i,l,Y,Y).           \label{eq:jump}
\end{equation}
The first equality
is one-visit switching in \eqref{eq:clock} for the deterministic
erasure at $l$. Put $W=A(Y,Y)$, and in the marked pair law with
endpoints weighted by $Y_aY_b A(a,b)/W$ write $C_*$ for the
marked component and $A'$ for the pair left off $C_*$. Zero mass
cases are immediate. Put $d=A(i,l)-A'(i,l)$. Summing
\eqref{eq:firstloss} and \eqref{eq:visits} against $Y_aY_b$ gives
\[
 \begin{aligned}
   W\E_*d &=J_A(i,l,Y,Y),\\
   W\PP_*(i,l\in C_*)&=2A(i,l)(AY)_i(AY)_l-W\E_*[d^2].
 \end{aligned}
\]
For visits to $i$ avoiding $l$, first erase the component of $l$
in two vacua as in \eqref{eq:clock}, then apply the one-visit
identity on the remainder with pair $A_{(l)}=A-\Delta_l A$. This gives
\[
 A(a,b)\PP^{ab,0}(i\in C_{ab},\,l\notin C_{ab})
     =\E_l[A_{(l)}(a,i) A_{(l)}(i,b)] .
\]
Sum against $Y_aY_b$ and subtract from the total weight $(AY)_i^2$
of pairs visiting $i$ to obtain
\[
 \begin{aligned}
   W\PP_*(i,l\in C_*)&=(AY)_i^2-\E_l[((A-\Delta_l A)Y)_i^2]\\
      &=2A(i,l)(AY)_i(AY)_l-\E_l[(\Delta_l A\,Y)_i^2].
 \end{aligned}
\]
Both formulas include $i=l$. Equate the two expressions and
bound one factor of the pair loss by $A(i,l)$ to get
\eqref{eq:jump}.

\begin{lemma}\label{lem:row}
Fix $T<\infty$. For $R\ge R_1(T)$ along the chosen sequence,
uniformly over $0\le t\le T$, $|f|\le Y$, $v\in V$ and all
remaining graphs $D$,
\begin{equation}
  \left|\E(B_t f)_v-(P_t^D f)_v\right|
                  \le C_T\sqrt{\xi_R}\, B(v,Y).            \label{eq:relative}
\end{equation}
The error factor is independent of the size of the row $B(v,Y)$.
Also $\|Q_t\|_{\infty\to\infty}\le C_T$ and, for every $\eta>0$,
\begin{equation}
 |Q_t(i,l)|\le R_t(i,l)+C_{\eta,T}/N,\qquad
 R_t\ge0,\quad \max_i\sum_l R_t(i,l)\le\eta                \label{eq:tail}
\end{equation}
for $R\ge R_2(\eta,T)$. The thresholds and constants are independent
of the free box and the weakened or deleted subgraph, including
any realization of a random remainder. The matrix $R_t$ may
depend on $D$.
\end{lemma}
\begin{proof}
All $L_s$ have bounded absolute row sums by bulk domination.
The order $0\preceq Q_t\preceq L_0$ and the symmetric row
bound give $\|Q_t\|_{2\to2}\le C$. We use the resolvent identity
$Q_t=L_0-t L_0 E Q_t$.
Split $L_0=L_{\rm n}+L_{\rm f}$ at displacement $\rho R$.
The near part has row sums at most $\zeta$, arbitrarily small
for small enough fixed $\rho$ and large $R$ by \eqref{eq:tight}.
The far part has entries bounded by $C_\rho/N$. Each row of
$L_{\rm f} E Q_t$ has $\ell^2$ norm bounded by $C_\rho/\sqrt N$,
hence bounded $\ell^1$ norm. Taking $T\zeta<1/2$ absorbs the near
term of the equation for the absolute row norm. By symmetry the
column norm is now bounded as well. Consequently the entries of
$L_{\rm f} E Q_t$ are bounded by $C_{\rho,T}/N$. Keeping the
row bound on $Q_t$ just obtained, decrease $\rho$ to make the
row sum of $L_{\rm n}+t L_{\rm n} E |Q_t|$
at most $\eta$, proving \eqref{eq:tail}. Absolute values of matrices
in this estimate are entrywise.

For the stochastic estimate use the information from rings and
components revealed up to time $s$. Each ring at $l$ removes
$\Delta_l B_s/X$ from $L_s$ at rate $1/X$, with a zero jump
if the site is gone. By \eqref{eq:jump} the conditional drift is
\[
 -\frac{1}{X^2}\sum_{l\in S}(B_s)_{\cdot l}(B_s)_{l\cdot}
 =-L_s E L_s .
\]
Here the pre-jump matrix is used in the rate. At any fixed finite
mesh these are bounded finite-state jump processes. The deterministic
$Q_s$ solves the same differential equation without the jumps.
The following choice of a time-dependent test eliminates the
quadratic difference of the two matrices.
For fixed terminal $t$ set
\[
    b_s=f-(t-s)E Q_t f,\qquad e_s=L_s b_s-Q_t f
                       \qquad (0\le s\le t).
\]
The resolvent identity gives $e_0=0$ and the row bound gives
$|b_s|\le C_TY$. Since $\partial_s b_s=E Q_t f$, the drift of
$e_s$ is $-L_s E L_s b_s+L_s E Q_t f=-L_s E e_s$. The conditional rate of squared jumps in coordinate $i$
is at most
\[
 \frac{C_T}{X^3}\sum_{l\in S}G_c(i,l)J_c(i,l,Y,Y)
                       \le C_T\xi_R .
\]
Indeed the decrement is entrywise nonnegative, so the assertion
follows from \eqref{eq:jump}, Lemma~\ref{lem:mono} and \eqref{eq:noise}.
More precisely, $X^{-2}$ comes from squaring the normalized
decrement and $X^{-1}$ is the rate of a clock at a single site.
By the martingale isometry the compensated jump martingale
$e_s+\int_0^s L_u E e_u\,\dd u$ has
norm at most $C_T\sqrt{\xi_R}$ at each time in $[0,t]$ for
\[
              \|Z\|_*=\max_{i\in V}(\E|Z(i)|^2)^{1/2}.
\]
In this norm $\|L_s E e_s\|_*\le C\|e_s\|_*$ by the triangle
inequality and the deterministic majorant $G_c/X$. Gronwall gives
$\max_i(\E|e_s(i)|^2)^{1/2}\le C_T\sqrt{\xi_R}$.
The maximum was taken \emph{after} the second moment at each
coordinate. No estimate on the expectation of a random maximum
is needed. For the mean at $v$, return to the drift and keep
$L_s(v,z)\le B(v,z)/X$ in its first factor. Hence
\[
      |\E e_t(v)|\le
      \int_0^t\sum_{z\in S}\frac{B(v,z)}{X}\E|e_s(z)|\,\dd s
      \le C_T\sqrt{\xi_R}\,B(v,Y)/X .
\]
Since $b_t=f$ this proves \eqref{eq:relative}.
\end{proof}

\section{Noisy observations and orthogonality across a cut}
\label{sec:soft}

We return to the two components of the bond derivative. The
cancellation below takes place in their full joint measure,
before we condition on either component.

\begin{theorem}\label{thm:soft}
For every fixed $t>0$, uniformly over $0\le f\le Y$, free boxes
containing $V$ and increasing paths restoring the cut bonds,
\begin{equation}
 \frac{P_t^{D_1}(f,f)-P_t^{D_0}(f,f)}{NX}
   =\int f_a f_z
    \exp\{-t(|C\cap S|+|C'\cap S|)/X\}\,\dd\nu+o(1).         \label{eq:inc}
\end{equation}
In particular the left side has nonnegative lower limit along
the chosen radii. The sign assertion is asymptotic.
\end{theorem}
\begin{proof}
By \eqref{eq:soft}, \eqref{eq:bond} and \eqref{eq:law}, the
left side is the integral of $(W_t)_a(W_t)_z$. Here $P_t$ without
a graph label and $W_t$ always refer to the graph at that point of
the interpolation. Put $r_a(C)=f_a e^{-t|C\cap S|/X}$ and
define $r_z(C')$ similarly. Symmetry of the joint measure gives
the exact identity
\begin{align}
 &\int\big[(W_t)_a(W_t)_z-r_a(C)r_z(C')\big]\,\dd\nu\nonumber\\
 &\qquad=\int\big[(W_t)_a+r_a(C)\big]
              \big[(W_t)_z-r_z(C')\big]\,\dd\nu .           \label{eq:exchange}
\end{align}
Indeed the two mixed integrals cancel under exchange of the
triples $(u,a,C)$ and $(v,z,C')$. The first bracket on the
right is bounded by $1+C_t$ by Lemma~\ref{lem:row} and stays
fixed given the oriented bond, parameter, $a$ and $C$.

This ordering matters. The second component is drawn on the
complement of the first. There is no need to assert any exchange
symmetry for that conditional distribution.

\paragraph{Changing the graph for the second row.}
First replace $(W_t)_z$ by $(W_t^H)_z$, where
$W_t^H=f-(t/X) E P_t^H f$. The resolvent identity is
\[
 P_t-P_t^H=(I-(t/X)P_t^H E)D_C(I-(t/X) E P_t).
\]
It follows by multiplying on the left by $I+(t/X)B E$
and on the right by $I+(t/X)E G$, so it remains true after
extending a depleted matrix by zero. In particular
\[
 |(W_t-W_t^H)_z|
 \le C_t\one_{\{z\in S\}}\left[\ell_C(z)
       +\sum_{w\in V}|P_t^H(z,w)|\ell_C(w)/X\right].
\]
This uses entrywise nonnegativity of $D_C$ and the bound on $W_t$.
The integral of the first term tends to zero by
Proposition~\ref{prop:omega}. For the second use \eqref{eq:tail}.
Its small row remainder costs $C_t\eta$ since $\ell_C$ is bounded.
The part bounded by $C_{\eta,t}/N$ costs $o(1)$ for each fixed
$\eta$ by \eqref{eq:off} and \eqref{eq:block}. Then take
$\eta\downarrow0$.

\paragraph{A single conditional sum.}
Now the $z$ sum at fixed first component contains
\[
    \sum_z B(v,z)(W_t^H)_z=(P_t^H f)_v .
\]
By Lemma~\ref{lem:row} and \eqref{eq:clock}, up to $o(1) B(v,Y)$,
this equals
\[
    \sum_z B(v,z) f_z\,\E_H^{vz,0} e^{-t|C'\cap S|/X}.
\]
The last expression is precisely the conditional sum of the
$r_z(C')$ term. The absolute error in this unnormalized sum is bounded by
$C_t\sqrt{\xi_R}\,B(v,Y)$. After multiplication by the bounded
first bracket we can sum over the remaining data, since
\[
 \frac1{NX}\sum_e\int\dd K_e\sum_{u,v}\sum_{a\in V}
       G(u,a)\E^{ua,0}B(v,Y)=\int 1\,\dd\nu\le C.
\]
This is the reason for the relative error in Lemma~\ref{lem:row}. More precisely, if
$\delta_R=J_c(Y,Y,Y,Y)/(NX)^2$, the absolute value of
\eqref{eq:exchange} is bounded by
\[
  C_t\big(\Omega_R+\eta+\sqrt{\xi_R}\big)+C_{\eta,t}\delta_R
\]
for each fixed $\eta>0$ and all sufficiently large $R$.
Let $R\to\infty$ before $\eta\downarrow0$. This proves
\eqref{eq:inc}.
\end{proof}

\subsection{Orthogonality across the shell}

\begin{corollary}\label{cor:separator}
For each cube and all but countably many $h>0$,
\begin{equation}
       ((I-\Pi_h)f,(I-\Pi_h)g')_\mu=0                       \label{eq:separator}
\end{equation}
for all smooth compactly supported tests $f,g'$ strictly inside
and strictly outside the cube, respectively.
\end{corollary}
\begin{proof}
First use nonnegative tests and choose a common continuity point
for the projection energies of $f,g',f+g'$. Take $R>1/h$
and $V$ large enough as in Section~\ref{sec:end}. Rescale tests by
constants when using \eqref{eq:inc}. By Proposition~\ref{prop:hard}
the matrix
$A=P_\infty^{D_0}-P_\infty^{D_1}$ is positive semidefinite.
The graph $D_0$ is disconnected and the exact predictors use
separate subspaces in its two parts. Thus the mixed entry of
$P_\infty^{D_0}$ is zero. On each diagonal, say for $f$,
\[
 0\le A(f_R,f_R)\le
    (P_t^{D_0}-P_\infty^{D_1})(f_R,f_R)
 \le (P_t^{D_1}-P_\infty^{D_1})(f_R,f_R)+o(NX)
\]
for fixed $t$. Apply Cauchy--Schwarz to $A$ and take the free
limit at fixed $R$, using the error uniformity in
\eqref{eq:inc}. After division by $NX$, take the upper limit
in $R$ and then let $t\to\infty$. In symbols the order at fixed
$h$ is
\[
       \lim_{t\to\infty}\ \limsup_{R\to\infty}\
                    \lim_{D_1\uparrow\Z^3}.
\]
Only the full-graph prediction energies on the right need their
continuum limit. Lemma~\ref{lem:project}
makes both bounds zero. The mixed entry of $P_\infty^{D_1}$
divided by $NX$ converges to the left side of \eqref{eq:separator}
by polarization of \eqref{eq:project}.

For the simultaneous assertion use countable families of
nonnegative smooth tests dense in the nonnegative tests in each
rational open box compactly contained in the interior or exterior,
with finite sums and rational positive dilations. Exclude the
countably many discontinuities for them and their sums. Partitions
of unity and smooth positive majorants on such boxes extend the
assertion by linearity and density to all the indicated tests.
Uniform convergence with a common compact support suffices for
covariance norm convergence.
\end{proof}

\section{Locality of the inverse covariance and the contradiction}
\label{sec:inverse}

\begin{proof}[Proof of Theorem~\ref{thm:fourth}]
We finish the contradiction under $d_R(K)\to0$.
By Parseval's identity for the tempered covariance measure $\mu$
and its Fourier transform, $f\mapsto\widehat f$ is an isometry
from $\cH$ into $L^2(w(q)\,\dd q/(2\pi)^3)$ with the usual
conjugation symmetry for real tests. It is onto. Smooth compactly
supported functions are dense for this locally finite spectral
measure, and their inverse transforms are Schwartz functions.
Smooth spatial cutoffs converge in Schwartz topology and hence
in covariance norm by temperedness.

For each real $b\in C_c^\infty$ the linear functional
$f\mapsto\int b f$ has representative $v_b\in\cH$ with
$\widehat v_b=\widehat b/w$ by \eqref{eq:spec}. Suppose $b,d$ have
supports strictly inside and strictly outside some cube respectively.
Choose $h$ as in Corollary~\ref{cor:separator}, smaller than their
two distances from the boundary. Write $\cH_0$ for the range of
$\Pi_h$. Let $\cH_-,\cH_+$ be the closed spans of the residuals
$(I-\Pi_h)f$ for smooth compact tests in the inner and outer open
regions at distance greater than $h$. Then
\[
               \cH=\cH_-\oplus\cH_0\oplus\cH_+ .
\]
Both residual spaces are orthogonal to $\cH_0$ by definition
and to each other by \eqref{eq:separator}. Their orthogonal sum
with $\cH_0$ is closed, since a Cauchy sequence is Cauchy in
each component. To see that they span, split each compact test
between these three open
regions. The two interfaces at distance exactly $h$ are null
for Lebesgue measure. Removing vanishing neighbourhoods of them
by smooth cutoffs costs $o(1)$ in ordinary $L^2$, hence in
covariance norm. Indeed, for a compact $B$ and
$\operatorname{supp}f\subset B$, Cauchy--Schwarz gives
\[
             \|f\|_\mu^2\le \mu(B-B)\|f\|_{L^2}^2 .
\]
Each remaining test off the shell is the sum of its projection
and residual.

Since the functional of $b$ vanishes on the shell and on all
exterior tests, $v_b\in\cH_-$. Likewise $v_d\in\cH_+$. Thus
\begin{equation}
          0=(v_b,v_d)_\mu=
     \int \overline{\widehat b(q)}\,\widehat d(q)
                            \frac1{w(q)}\,\frac{\dd q}{(2\pi)^3}.
                                                               \label{eq:inverse}
\end{equation}
Take $d$ supported away from zero and let $b$ run through a
nonnegative smooth approximate identity of mass one at zero, in
a cube missing the support of $d$. Since $|\widehat b|\le1$,
the rapid decay of $\widehat d$ and polynomial bound on $1/w$
allow dominated convergence. Hence the inverse Fourier transform of $1/w$ is
supported at the origin. Such a distribution depends on a
finite jet there. Indeed it has finite order $m$ on a compact
neighbourhood. After subtracting the Taylor polynomial through
degree $m$ near zero, multiply the remainder by a smooth cutoff
equal to one near zero and supported at radius $\epsilon$. Its
derivatives through order $m$ tend uniformly to zero by Taylor's
formula and the $O(\epsilon^{-j})$ bounds for cutoff derivatives
of order $j$. Thus the distribution is a finite sum of derivatives
of the point mass, so $1/w=P$ almost everywhere for a polynomial $P$.

The continuous polynomial is nonnegative and bounded by
$C\prod_i(1+q_i^2)$ everywhere by \eqref{eq:spec}. It has degree
at most two separately in each coordinate. Sign changes and
permutations of the axes preserve $\mu$ and therefore $P$. Write
\[
   P(q)=a_0+a_1\|q\|_2^2+
            a_2\sum_{i<j}q_i^2q_j^2+a_3 q_1^2q_2^2q_3^2 .
\]
All $a_i$ are nonnegative by taking zero, one, two or three
coordinates equal to a common large value and the rest zero.
For $s>0$, Fourier inversion gives
\[
  \int e^{-\|x\|_2^2/(2s^2)}\mu(\dd x)
   =\frac{s^3}{(2\pi)^{3/2}}
       \int e^{-s^2\|q\|_2^2/2}w(q)\,\dd q .
\]
If $a_0>0$ the right side stays bounded, contrary to
\eqref{eq:cone} at infinity. If $a_0=a_1=0$, at least one of
$a_2,a_3$ is positive since $P>0$ almost everywhere. Then
$w(q)\ge c\|q\|_2^{-4}$ almost everywhere near zero, contradicting
local integrability. Thus $a_1>0$,
$w(q)\le a_1^{-1}\|q\|_2^{-2}$ and the displayed integral is at
most $Cs^2$. On small dyadic scales it is at least
$e^{-3/2}s^{7/4}$ by \eqref{eq:cone}. This is impossible and
proves \eqref{eq:point}. Finally choose $K$ larger than the
diameter of the union of the four test supports. Each $F_i$
has sum at least $c_i N$ for large $R$. Sum \eqref{eq:point}
with the nonnegative weights and use $N^4 g^2=(NX)^2$.
This gives \eqref{eq:target} on the same radii for every such
quartet. The row bound and \eqref{eq:floor} also give
$G_c(F_i,F_i)\asymp NX$ there, so using the product of the four
standard deviations as denominator preserves the strict bound.
\end{proof}

\section{The limiting spin field}\label{sec:field}

\begin{proof}[Proof of Corollary~\ref{cor:field}]
We give an explicit tightness argument. Choose a smooth partition
of unity $\psi(x-m)$, $m\in\Z^3$, with $\psi$ supported in
$(-1,1)^3$. One can normalize translates of a bump positive on
$[-1/2,1/2]^3$ by their periodic sum. For $m,n\in\Z^3$ take
the coefficients
\[
  Z_{m,n}=\mathcal S_R\big(\psi(x-m)e^{\pi i n\cdot(x-m)/2}\big).
\]
Their second moments are uniformly bounded by the row estimate
\eqref{eq:slide}, since every test is bounded and supported in a
translate of the same cube. Hence
\[
          \E\sum_{m,n}(1+|m|+|n|)^{-8}|Z_{m,n}|^2\le C .
\]
The balls for this weighted square norm have compact closure
in the square norm with exponent $-10$, by truncating the tail.
Thus the arrays are tight in the latter separable Hilbert space.

For a Schwartz test $f$, expand $\theta(y)f(m+y)$ on the torus
$[-2,2]^3$ in the exponentials $e^{\pi i n\cdot y/2}$, with
$\theta\in C_c^\infty((-2,2)^3)$ equal to one on the support of
$\psi$. The coefficients decay faster than any power jointly in
$m,n$, uniformly for bounded sets of Schwartz tests, by integration
by parts. Pairing these coefficients with $Z_{m,n}$ and summing
gives $\mathcal S_R(f)$ by the partition of unity. It defines a
continuous linear reconstruction from the latter Hilbert space
to tempered distributions. This proves tightness and subsequential
existence.

To pass fourth moments to the limit we need only the upper
pairing bound in \cite[(6.44)]{adc}. We give the argument including
repeated labels. On a finite graph take an even list
$A=(i_1,\ldots,i_{2m})$ of marks and fix the total in the
$A,0$ expansion. The component of $i_1$ contains at least one
other mark, counted with multiplicity. On the event that it
contains $i_j$, switch $i_1i_j$ into the second colour, using
the empty path for a repeated site. The union bound and summation
over totals give
\[
  \langle\sigma_A\rangle\le
  \sum_{j=2}^{2m}G(i_1,i_j)
         \left\langle\prod_{k\ne 1,j}\sigma_{i_k}\right\rangle .
\]
Iterate over all pairings and pass to the free limit.
For fixed $f\in C_c^\infty$, each pairing with weights $|f_R|$
costs at most $(C_f NX)^m$ by \eqref{eq:slide}. The uniform
eighth-moment bounds on $\mathcal S_R(f)$ and H\"older's inequality
give uniform integrability of products of up to four fields.
Thus joint fourth cumulants pass to the limit, and \eqref{eq:target}
gives the strict sign for every fixed quartet on the same sequence.

For a reflection $\vartheta$ across a coordinate plane through
zero and a bounded continuous cylinder function $F$ of tests
supported in the positive open half-space, the expectation of
$\overline{F(\vartheta\mathcal S_R)}F(\mathcal S_R)$ is nonnegative.
For compact tests this follows in free boxes symmetric about the
plane, by conditioning on the plane spins and taking the squared
modulus of a conditional mean. Pass to free exhaustion and then
to the field limit. Schwartz tests on the same side follow by
smooth cutoffs and bounded convergence.
\end{proof}

\section*{Finite certificates and partial formalization}
\addcontentsline{toc}{section}{Finite certificates and partial formalization}
The proofs use no numerical input. The supplement is released under Apache-2.0.
\begin{center}
\href{https://github.com/tzu-chen/ising-fourth-cumulant}{\texttt{github.com/tzu-chen/ising-fourth-cumulant}}
\quad\href{https://github.com/tzu-chen/ising-fourth-cumulant/tree/v0.1.0}{\texttt{v0.1.0}}\\[2pt]
\href{https://github.com/tzu-chen/ising-fourth-cumulant/tree/25d4b98ded2f2e8093a53fb0a7ac6d5cbd1ff416}{\texttt{25d4b98ded2f2e8093a53fb0a7ac6d5cbd1ff416}}
\end{center}
From the repository root, \texttt{python3 -B certificates/verify.py}
reproduces seven exact finite checks of signs, counts, spin sums,
bond responses and erasures. The \texttt{SHA256SUMS} file covers
the sources and reference outputs.

The Lean~4 proofs include the switching and meeting identities
through \eqref{eq:meet}, the free limit, Proposition~\ref{prop:counts}
for arbitrary finite labelled totals, and the fixed-total step
of Proposition~\ref{prop:transport}. They also show that the radii
satisfying \eqref{eq:record} or \eqref{eq:scales} form an unbounded set,
assuming a positive critical coupling with infinite susceptibility
and finite susceptibility below it. Theorem~\ref{cor:integratedonebubble},
the estimates \eqref{eq:point}--\eqref{eq:target} and
Corollary~\ref{cor:field} remain outside the formalization.

\paragraph{Use of AI.}
Language models were used extensively to develop and review the arguments,
write the paper and prepare the checks and Lean proofs.

\end{document}